\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.12in,textheight=9in,centering,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Bass--Quillen through dimension four in mixed characteristic (0, p) for p \unichar{8805} 5},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Projective modules over polynomial rings and symplectic completion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\DeclareMathOperator{\Um}{Um}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\ESp}{ESp}
\DeclareMathOperator{\SK}{SK}
\DeclareMathOperator{\NK}{NK}
\DeclareMathOperator{\GW}{GW}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\sr}{sr}
\DeclareMathOperator{\htp}{ht}
\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Hyp}{\mathbb H}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\newcommand{\p}{\mathfrak p}
\newcommand{\WE}{W_{\!E}}
\newcommand{\dual}{^{\mathsf t}}
\newcommand{\lift}[1]{\widetilde{#1}}
\newcommand{\bibdoi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\title{\LARGE\bfseries Bass--Quillen through dimension four\\[3pt]
in mixed characteristic \((0,p)\) for \(p\ge5\)}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\qquad Peiwei Wu}
\date{December 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
Every finitely generated projective module over \(R[T_1,\ldots,T_n]\)
is free for \(n\ge1\) if \(R\) is regular local of mixed characteristic
\((0,p)\), \(\dim R\le4\) and \(p\ge5\). Ramification and the residue
field are unrestricted. Over any Noetherian base of dimension at most
four with \(6\) invertible, every finite stably free module over a
polynomial ring is extended from the base. The critical step in rank
two is to cancel the last symplectic plane. Over a local base we reduce
a unimodular four-entry row over \(R[T]\) to a triple modulo a constant.
The alternating symbol of the triple determines the elementary orbit
of the four-entry row when the constant is appended. On the split
seven-dimensional quadric we complete the twelfth power of the first
coordinate symplectically. One integral linear matrix gives the stable
symplectic classes by hyperbolization. This permits comparison across
a singular special fiber. Twelve is optimal over every field of
characteristic different from two. At \(2\) and \(3\) we give exact
one-variable freeness criteria in dimension four.
\end{abstract}

\section{Introduction}\label{intro}

The Bass--Quillen conjecture asks whether every finite projective module
over a polynomial ring over a regular Noetherian ring is extended from
the coefficient ring \cite[Problem~IX]{Bass}, \cite{Quillen}.
Over a local base the question is one of freeness.
The difficult case occurs when the residue prime
lies in the square of the maximal ideal. Even if the base is regular,
its reduction modulo that prime can be singular or nonreduced.

\begin{theorem}\label{main}
Let \((R,\m)\) be a regular local ring of mixed characteristic
\((0,p)\), where \(p\ge5\) and \(\dim R\le4\). For every \(n\ge1\)
all finitely generated projective modules over \(R[T_1,\ldots,T_n]\)
are free.
\end{theorem}

For example, over the \(p\)-adic integers consider
\[
 R=\Z_p[[x_1,x_2,x_3,x_4]]/
       (p-x_1^3-x_2^3-x_3^3-x_4^3).
\]
The linear term \(p\) makes this a regular local fourfold with parameters
\(x_i\). The initial form of \(p\) is the nonzero cubic \(\sum x_i^3\).
Its partial derivatives have no common projective zero for \(p\ge5\).
A product of three linear forms would be singular at their intersections.
Thus no change of parameters makes this initial form monomial.
Our proof chooses a divisor from the row in place of factoring \(p\).

\subsection*{Relation to previous work}
In dimension four the last row to be completed has length four.
The distinction between linear and symplectic completion already
appears in the lower-dimensional results. Murthy \cite{Murthy}
treated one variable over a regular local ring of dimension two
(see also \cite[p.~610]{Rao}). Rao
\cite[Theorem~2]{Rao} proved freeness in one variable over a regular
local threefold of residue characteristic different from two and
three. His Theorem~1 has a wider scope. Over a Noetherian local ring
of dimension \(d\) with \(d!\) invertible it gives, in length \(d+1\)
over the polynomial ring in one variable, an elementary representative
whose first entry is a \(d!\)-th power. For \(d=4\), Suslin's theorem
\cite[Theorem~2]{factorial} then gives linear completion in length five,
even on the singular double used below. For a regular local fourfold
with \(6\) invertible, Sharma \cite[Corollary~1.0.3]{Sharma} gives
elementary transitivity in this length.

In dimension three Rao also proved linear completion of triples over
the polynomial ring in one variable for a local base with \(2\)
invertible \cite[Theorem~3.1]{RaoThree}. With \(6\) invertible his
Corollary~3.3 gives extension of stably extended projectives in several
variables over a Noetherian threefold. The closest precedent for the
four-entry row is the theorem of G.~Sharma and S.~Sharma
\cite[Theorems~1.6 and~1.7]{SS}. Over a three-dimensional Noetherian
local ring with \(6\) invertible they obtain symplectic completion in
one variable, also relative to ideals of the coefficient ring.

For regular local rings containing a field, and in the unramified
case, the conjecture holds in arbitrary dimension
\cite[Corollary~4.4]{Popescu}. We recall the reductions since we
will use the field case on auxiliary rings. For a regular local ring
containing a field, the map from its prime field is geometrically
regular since the prime field is perfect. By Popescu's
theorem \cite[Tag 07GC]{Stacks} an idempotent and its defining equation
descend to a smooth algebra of finite type. Localizing at the contraction
of the maximal ideal gives the geometric case of Lindel
\cite[p.~319]{Lindel}. Quillen patching gives extension for a nonlocal
base. In unramified mixed characteristic the map from \(\Z_{(p)}\)
is flat by torsion-freeness. Its special fiber is regular since \(p\)
is a parameter, and its generic fiber is regular in characteristic
zero. Both fibers are geometrically regular. Approximation thus gives
an ind-smooth algebra over a discrete valuation ring. For
\(G=\GL_r\), \cite[Theorem~1.9]{GL} identifies vector bundles on
affine space over this algebra with those pulled back from the base.

Popescu \cite[Question~6]{PopQ} asks about \(C/(p-f)\) with \(C\)
regular local essentially smooth over \(\Z_{(p)}\) and \(f\in\m_C^2\).
If \(p\) survives, Theorem~\ref{main} applies in its dimension and
prime range. Otherwise the quotient contains a field.

Li \cite[Theorem~1.1]{Li} proves freeness on inverting a regular
parameter in a four-dimensional mixed-characteristic regular local
ring. For a mixed-characteristic regular local threefold \(B\), put
\(C=B[u]_{(\m_B,u)}\). Under \(T=u^{-1}\), \(C[1/u]\) is \(B[T]\)
with the monics inverted. Indeed a denominator outside \((\m_B,u)\)
has unit constant term, so its reversal is monic up to a unit.
Conversely a monic reverses to a polynomial with constant term one.
A basis and its inverse descend to inversion of one monic.
Horrocks' theorem \cite[Theorem~1]{Horrocks}, in the monic form
\cite[Theorem~3]{Quillen}, gives the three-dimensional polynomial
assertion even at the small primes. In dimension four
this route would require a five-dimensional parameter theorem.

In \cite[Theorem~B]{PW} we treated Henselian regular local rings
of mixed characteristic in which \(p\) is a unit times a product
of distinct parameters. Here the divisor depends on the row.
Neither comparison is needed for the proof.

\subsection*{Stably free modules over singular bases}
If \(D\) is Noetherian of dimension at most four and \(6\in D^\times\),
every finite stably free \(D[T_1,\ldots,T_n]\)-module is extended
from its value at zero (Theorem~\ref{many}). For one variable this
answers Swan's extension question \cite[Question~(B), p.~114]{Swan}
in that range, in the formulation of Sch\"appi \cite[p.~1]{Sch}.
In particular, if every finite stably free \(D\)-module is free,
the same holds over the polynomial ring. This is the Hermite
property in the sense of Lam. The restriction on the primes
matters. Sch\"appi \cite[Proposition~5.2 and Corollary~5.3]{Sch}
obtained a nonfree stably free module of rank two over \(D[T]\),
where \(D\) is a three-dimensional local ring. One can take a suitable
maximal localization of \(k[a,x,y,t]/(t^2+t(a^2+xy))\) for an
imperfect field \(k\) of characteristic two.

The extension assertion can fail for projectives of rank one.
For instance, \(D=\Q[s^2,s^3]_{(s^2,s^3)}\) is not seminormal,
since \(s^2,s^3\) lie in \(D\) but \(s\) does not. Multiplying \(s\)
by a denominator with nonzero constant term leaves a linear term.
By the Traverso--Swan theorem \cite[I.3.11]{WeibelBook},
\(\operatorname{Pic}(D[T])\ne0\), whereas \(\operatorname{Pic}(D)=0\).
A stably free line would be free by taking determinants.

\subsection*{The last symplectic plane}
Write \(A=R[T]\), \(e=(1,0,\ldots,0)\) and
\(J_{2l}=J_2^{\perp l}\), where
\(J_2=E_{12}-E_{21}\) in matrix-unit notation.
For rows the pairing is \(uJv\dual\). We denote by \(\Um_j(A)\)
the rows generating the unit ideal and by \(E_j(A)\) the elementary
linear group. Throughout, statements about completion and transitivity
concern unimodular rows. The relative completion in the next theorem
is symplectic, in the same size as the absolute completion.

\begin{theorem}\label{sympmain}
Let \(R\) be any Noetherian local ring of dimension at most four
with \(6\in R^\times\). Then \(\Um_4(R[T])=e\Sp_4(R[T])\).
For every ideal \(I\subset R\), a row congruent to \(e\) modulo
\(I[T]\) admits a completion congruent to the identity modulo \(I[T]\).
\end{theorem}

In particular, this extends the dimension-three completion theorem
of Sharma and Sharma by one dimension. Here \(R\) may be singular
and the residue prime may be a zero divisor. Regularity of the original
base \(R\) enters the proof of Theorem~\ref{main} only in passing
from finite projective modules to stably free ones.

A unimodular row \(u\) splits off a plane with any partner of pairing
one. Completing \(u\) symplectically amounts to finding a symplectic
basis of \(u^\perp/Au\). In length four this quotient has rank two.
It is also the object that remains when one tries to cancel the last
standard plane from a stabilized rank-two projective with its determinant
pairing. This explains why a linear completion alone would leave a
cancellation problem.

After the elementary cases have been removed, Sections~\ref{prelim}
and~\ref{cutsec} reduce a four-entry row to a triple modulo one
constant \(c\). Three equations can leave a curve over the punctured base.
We must separate both length-two fibers and pairs consisting of an
affine point and a point at infinity. A conductor then converts a power
of \(1/T\) times the last entry into a constant.

Over \((R/c)[T]\), with \(\dim R/c\le3\), equality of alternating
symbols gives a stably elementary congruence in size four. The symbol
and the appended orbit respect the same addition of triples.
Sections~\ref{forms}--\ref{appendsec} show that the second invariant
factors through the first, without recovering the orbit of the triple.
Lifting the congruence requires an extra coordinate. The resulting
length-five problem over \(R\times_{R/c}R\) takes up to two cuts.
The weak Mennicke relation then lets us compare two triples by
taking their difference. A dual of one triple gives its negative
both for the alternating symbol and for the appended row.

Write \(P_l(a,t)=(a^l,t)\) for a row with head \(a\) and tail \(t\).
The comparison gives a representative \(P_{12}(u)\). Over a field
of characteristic different from two, the hyperbolization of a
linear completion of \(P_6\) descends to a symplectic frame of size
four. Its first-row degree has rank twelve. The key observation in
Section~\ref{field} is
that rescaling one coordinate by an indeterminate leaves the stable
linear class unchanged. It follows that the degree is hyperbolic,
so it is exactly the degree of \(P_{12}\).

Two different features of the frame enter Section~\ref{frames}.
Its stable class lifts integrally, which permits alignment modulo
\(p\) even over a singular base. Its value at the base point is the
identity, which clears rational denominators at a fixed finite
precision. We separate the \(p\)-power torsion before using this
second argument. In Section~\ref{cancel}, a square root of an
alternating pencil supplies the stable isometry needed in rank two,
even when \(\SK_1(R[T])\) is nonzero.
Patching then gives the result in several variables. Sections~\ref{lattice} and~\ref{small} treat the remaining
tests at the small primes.

All rings are commutative with identity. Local coefficient rings are
Noetherian. In freeness, extension and \(K_0\) arguments, projective
modules are understood to be finitely generated. A regular element
means a nonzerodivisor, and \(D/c\)
denotes \(D/(c)\). We write \(u\sim_E v\) for elementary equivalence.
An elementary row is one equivalent to \(e\). A row whose entries
apart from one already generate the unit ideal is elementary, by
making the spare entry one, clearing the others and using a signed
elementary interchange.

\section{Stable range and lifting over a double}\label{prelim}

Over a double we shall remove a plane in length six and a single
coordinate in length five. Stable range suffices for the first task.
\begin{lemma}\label{sr}
Let \((D,\n)\) be local of dimension \(d\). Then
\(\sr(D[T])\le\max(2,d+1)\). The elementary group is transitive on
rows of length at least \(\max(3,d+2)\).
\end{lemma}

\begin{proof}
We use Bass stable rank, so a bound \(r\) means that a unimodular row
of length \(r+1\) can be shortened by adding multiples of the last entry
to the others. Write \(B=D[T]\). For \(d\ge1\), given a row
\((a_1,\ldots,a_{d+1},b)\), first shorten it modulo \(\n B\), lifting
the coefficients. This is possible since a polynomial ring in one
variable over a field has stable rank at most two. On
\[
 U=\Spec B_b\setminus V(\n B_b)
\]
every prime \(\mathfrak q\) contracts to \(\p\ne\n\), so
\(\htp\mathfrak q\le\dim D_{\p}[T]\le d\).
Successively modify \(a_i\) by \(b\lambda_i\), \(\lambda_i\in\n B\),
so that it misses the generic points of the zero set of the preceding
entries on \(U\). For each generic prime containing \(a_i\) take an
element of \(\n B\) outside that prime and in all the other generic
primes, and add these choices to obtain \(\lambda_i\). Such elements
exist by incomparability and multiplication. Each step drops the
dimension by at least one. The shortened row works on \(U\), on the
closed fiber by construction, and on \(V(b)\) by the original
unimodularity. For \(d=0\) the base is Artinian and the bound two
lifts across the nilpotent ideal \(\n B\).

Shortening persists in larger lengths. In a longer row replace its
last two entries \(a,b\) by \(ax+by\), with \(x,y\) taken from a dual.
Shorten this row. Restoring \(a\) as the penultimate entry absorbs
the multiples of \(ax\), leaving only additions from \(b\).
Induction and the spare entry argument give transitivity.
\end{proof}

Two different size bounds enter the proof. By Vaserstein's
stability theorem \cite[Remark III.1.2.5]{WeibelBook},
\(\GL_j(B)/E_j(B)\to K_1(B)\) is an isomorphism for
\(j\ge\max(3,\sr(B)+1)\). With Lemma~\ref{sr} this gives
\[
 \GL_j(D[T])\cap E(D[T])=E_j(D[T])
       \qquad(j\ge\max(3,d+2)),
\]
where \(E\) denotes the stable elementary group. For any local
\(R\) of dimension at most four
the stable dimension of \(A=R[T]\) is at most \(4\) by
Lemma~\ref{sr}. Thus van der Kallen's theorem
\cite[Theorem~4.1]{vdK} applies at \(j=4\), since \(2j-4=4\).
The orbit set \(\Um_4(A)/E_4(A)\) is an abelian group with identity
\([e]\). Whenever both left-hand rows are unimodular it satisfies
\begin{equation}\label{wms}
 [a,t]+[1-a,t]=[a(1-a),t].
\end{equation}
To see this in the original presentation, set \(d'=1-a\) and choose
\(1+q\) inverse to \(d'\) modulo the tail. Then
\(a(1+q)\equiv q\) there, so \([a,t]+[1+q,t]=[q,t]\).
Add \([(d')^2,t]\) to both sides and use the square multiplication
rule \cite[Lemma~3.5(v)]{vdK}. Modulo the tail,
\((1+q)(d')^2\equiv d'\) and \(q(d')^2\equiv ad'\), and the
differences are elementary changes of the head. This gives
\eqref{wms} as in \cite[Lemma~3.1]{vdKE}. We also use
\cite[Lemma~3.5(iii)]{vdK} in the form
\[
 -[a,t]=[-x,t]\qquad\text{if }ax\equiv1\pmod{(t)}.
\]

\subsection{Moving a symplectic frame}
In a standard plane orthogonal to a space with alternating form
\(\psi\), we use the two isometries
\begin{equation}\label{shears}
\begin{aligned}
 (a,b,w)&\longmapsto(a+\psi(v,w)+\lambda b,b,w+bv),\\
 (a,b,w)&\longmapsto(a,b-\psi(v,w)+\lambda a,w+av).
\end{aligned}
\end{equation}
Expansion uses \(\psi(v,v)=0\). On a free complement each is a
product of elementary linear maps. The first fixes \(e\) and sends
\((a,1,w)\) to the second basis vector for \(v=-w,\lambda=-a\).

For the first basis vector the elementary linear and symplectic
orbits agree \cite[\S5, Lemma~5.5 and Remark~(a)]{SV}. The
corresponding equality for any unimodular row \cite[Lemma~2.16]{SS}
implies the following lemma. We give the dilation argument since
it will apply again to transport over a nonlocal base.
\begin{lemma}\label{transport}
Over any ring \(B\), elementary equivalence in even length preserves
symplectic completability.
\end{lemma}

\begin{proof}
Let \(u(Z)\) be the path obtained by multiplying the coefficient of
one elementary change by \(Z\). We first complete it locally on
\(\Spec B\). Some entry of \(u(0)\) is a unit locally. If unchanged,
it gives a partner which is a scalar multiple of the paired coordinate
vector. Project the remaining coordinate pairs off this plane. The
projections differ from the original vectors by multiples of the partner,
so their pairings are unchanged. This gives the required frame.
If the changing entry is the unit at zero, a symplectic elementary
operation restores it using the negative of the path coefficient.
For an addition from position \(i\) to position
\(j\) in different planes, with coefficient \(s\), the mate adds
\(-s\epsilon_j/\epsilon_i\) times position \(j'\) to position \(i'\),
where \(i'\) is paired to \(i\) and \(\epsilon_i=J_{i i'}\).
For paired positions the addition alone is symplectic. The restored
unit now gives a frame, which we transport back by the inverse operation.

On a finite principal cover with local frames \(g_s(Z)\) the matrices
\(g_s(Z)^{-1}g_s(Z+X)\) act on the right from \(u(Z)\) to \(u(Z+X)\).
Their value at \(X=0\) is \(I\). Replacing \(X\) by \(s^N X\)
clears the finitely many denominators in positive \(X\)-degree.
The symplectic and transport identities then hold after localization.
Their errors have zero constant term in \(X\) and coefficients killed
by powers of \(s\), so a further dilation gives the identities over
\(B[Z,X]\). The chosen powers of the cover elements generate \(B\).
Express \(1\) as a sum of their multiples and use the resulting
transports successively at the partial sums, starting at zero.
This gives a symplectic matrix taking \(u(0)\) to \(u(1)\).
\end{proof}

\subsection{Relative completion}
For any ring \(A\) and ideal \(\mathfrak a\), let
\(u\in\Um_j(A)\) satisfy \(u\equiv e\bmod\mathfrak a\). If \(uz\dual=1\),
then \(z'=e+(1-u_1)z\) satisfies \(u(z')\dual=1\) and \(z'\equiv e\bmod\mathfrak a\).
Thus \((u,e)\) is unimodular over \(A\times_{A/\mathfrak a}A\), with dual
\((z',e)\). A completion \((G,H)\) in \(\SL_j\), or in \(\Sp_j\)
for even \(j\), gives \(eG=u\), \(eH=e\) and \(G\equiv H\bmod\mathfrak a\).
Set \(C=H^{-1}G\) in the same group. Since \(eH=e\) implies \(eH^{-1}=e\),
\[
 eC=(eH^{-1})G=eG=u,\qquad C\equiv H^{-1}H=I\pmod{\mathfrak a}.
\]
Hence any matrix \(M\) with first row \(u\) satisfies \(eMC^{-1}=e\)
and \(MC^{-1}\equiv M\bmod\mathfrak a\).

Let \(R\) be local of dimension at most four, \(I\subsetneq R\),
\(A=R[T]\), \(B=(R/I)[T]\), and \(\mathfrak a=I[T]\). The double
\[
 D_I=R\times_{R/I}R
\]
is finite over the diagonal copy of \(R\), with underlying module
\(R\oplus I\). It is local since the two entries are simultaneously
units or nonunits, and has dimension \(\dim R\) by integrality.
The polynomial double is \(D_I[T]\). Write \(D_c=D_{(c)}\) for a
principal ideal. When \(c\) is regular, evaluation at \(0,c\) identifies
\(D_c\) with \(R[Z]/(Z(Z-c))\). We will use the double also when
\(c\) is a zero divisor. Write \(\ESp(B)\) for the stable elementary
symplectic group. In part~(1) a lift after stabilization is required
to be symplectic.

\begin{prop}\label{lift}\leavevmode
\begin{enumerate}
\item A matrix in \(\Sp_4(B)\) lifts to \(\Sp_4(A)\) if it lifts
after adjoining standard planes. In particular this holds for
\(\Sp_4(B)\cap\ESp(B)\).
\item If every length-five unimodular row over \(D_I[T]\) completes
in \(\SL_5\), every member of \(\SL_4(B)\cap E(B)\) lifts to
\(\SL_4(A)\).
\end{enumerate}
\end{prop}

\begin{proof}
Place the extra planes first. Each removal will leave a symplectic
block reducing to the prescribed smaller stabilization. An initial
lift exists by hypothesis, or by lifting the parameters of an
elementary symplectic word. The first row is \(e\) modulo \(I[T]\)
and has length at least six. On the double Lemmas~\ref{sr}
and~\ref{transport} complete the paired row symplectically. Right
multiplication by \(C^{-1}\) as above aligns this row and preserves
the reduction. Its partner now has the form \((a,1,w)\), with
\(a,w\) zero modulo \(I[T]\). The first shear in \eqref{shears}
with \(v=-w,\lambda=-a\) aligns the partner and reduces to the
identity. Orthogonality gives the required smaller block.

In the linear case a lifted elementary word supplies the initial
matrix. Each step aligns one row, using Lemma~\ref{sr} in sizes at
least six and the additional hypothesis in size five. The entries
below the pivot lie in \(I[T]\), so clearing its column by row
additions preserves the reduction.
\end{proof}

\section{Cutting by a constant divisor}\label{cutsec}

The reduction in this section is integral. The case of principal
interest is a row \((f,w_1,w_2,k)\) over a four-dimensional base.
After imposing \(f\) and the two modified middle entries, we want
the last entry, up to a unit on \(f=0\), to come from the base.
Even perfect separation in the affine chart can fail to give this.

\begin{example}\label{collision}
Over a field \(K\) put \(y=Y(Y-x)\), \(z=Yy\) and consider
\[
 D=K[x,y,z]_{(x,y,z)}\ \subset\ L=K[x,Y]_{(x,Y)},
\]
where \(K[x,y,z]\) denotes the indicated subalgebra. We have
\(z^2=xyz+y^3\). The extension is finite since \(Y^2=xY+y\)
and there is only one point over the origin. On \(y\ne0\) we have
\(Y=z/y\). Over \(y=z=0\) the equation is \(Y(Y-x)=0\), which on
\(Y\ne0\) forces \(Y=x\). Thus the fibers of \(L[1/Y]\) over \(D\)
have vector space dimension at most one. Yet \(Y^b\notin D\) for
every \(b>0\). The two specializations \(Y=0\) and \(Y=x\) agree on
\(D\) and take \(Y^b\) to \(0\) and \(x^b\), respectively. We must
exclude such coincidences before using a conductor.
\end{example}

\begin{lemma}[Constant divisor]\label{cut}
Let \((D,\n)\) be local of dimension \(d\ge3\). Suppose
\(m\ge2\), \(2m>d-1\), and
\[
 (f,w_1,\ldots,w_m,k)\in\Um_{m+2}(D[T]),\qquad
 f(0)=1,\quad f\equiv1\pmod{\n D[T]}.
\]
The row is elementary or is elementarily equivalent to
\((f,g_1,\ldots,g_m,c)\) with \(c\in\n\) and \(\dim D/c\le d-1\).
For a prescribed regular \(p\in\n\) one can also arrange
\(\dim D/(p,c)\le d-2\). If \(D\) is Cohen--Macaulay then \(c\)
is regular, and so is \(p\) on \(D/c\) when prescribed.
If \(w_1,\ldots,w_m,k\) belong to an extended ideal \(I[T]\),
the \(g_i\) can be kept in \(I[T]\).
\end{lemma}

Any row of the indicated length can be normalized as in the lemma.
Reduce it to \(e\) over the residue polynomial ring, which is Euclidean,
and lift the elementary moves. Scale the first entry by the inverse of
its constant coefficient and another entry by the reciprocal unit.
This diagonal operation is elementary. For a row already \(e\) modulo
\(p\) only the scaling is needed, and it preserves this congruence.

\begin{proof}
Write \(B=D[T]/(f)\). If \(B=0\) then \(f\) is a unit and the row
is elementary. Otherwise \(f\) has positive degree.
The equation \(f(0)=1\) makes \(T\) invertible in \(B\).
Introduce the coordinate \(Y=1/T\) and put
\[
 F_0(Y)=Y^a f(1/Y),\qquad a=\deg f,\qquad L=D[Y]/(F_0).
\]
The polynomial \(F_0\) is monic and reduces to \(Y^a\). Consequently
\(L\) is finite free and local, with \(Y\) in its maximal ideal,
\(B=L[1/Y]\), and \(\dim B\le d-1\). No point of \(\Spec B\)
lies over \(\n\).

\medskip\noindent\emph{Choosing the middle entries.}
For \(s_i,t_i\in D\) set
\begin{equation}\label{choices}
 h_i=w_i+(s_i+t_iY)k\quad\text{in }B,\qquad
 C=B/(h_1,\ldots,h_m).
\end{equation}
We will achieve all three of the following properties.
\begin{enumerate}
\item \(\dim C\le d-1-m\), with a negative upper bound denoting
the empty scheme.
\item For every \(\p\in\Spec D\) we have
\(\dim_{\kappa(\p)}(C\otimes_D\kappa(\p))\le1\).
\item No point at \(Y=0\) of the closure of \(\Spec C\) in
\(\Spec L\) lies over the image of \(\Spec C\) in \(\Spec D\).
\end{enumerate}
There are \(2m\) parameters. The first condition requires a dimension
bound on the cut. The other two require two smaller incidences to
disappear altogether. With the parameters indeterminate, the tail
generates \((k)\) modulo the \(h_i\), so \(k\) is a unit there.
Solving for the \(s_i\) leaves the \(t_i\) free. The incidence of
affine zeros is therefore affine \(m\)-space over \(\Spec B_k\),
of dimension at most \(d-1+m\).

For the second condition consider monic quadratic divisors of \(F_0\)
with invertible constant coefficient. The remainder on division by
\(Y^2+\alpha Y+\beta\) gives two equations in \(\alpha,\beta\), and
we invert \(\beta\). The scheme is of finite type with finite
geometric fibers, since a monic polynomial has finitely many monic
divisors over a field. It is thus quasi-finite and misses the closed
fiber, where \(F_0=Y^a\). Its dimension is at most \(d-1\).
In the universal quadratic quotient, free on \(1,Y\), invert the
determinant of multiplication by \(k\). The coefficients of
\(-w_i/k\) in this basis determine both \(s_i\) and \(t_i\).
This incidence therefore has dimension at most \(d-1\). It detects
every offending fiber. Extension to an algebraic closure preserves the
vector-space dimension of the fiber algebra. The latter is a quotient
of a polynomial ring in \(Y\) localized at \(Y\), with \(k\) a unit.
Length at least two therefore gives a monic quadratic
quotient with \(Y\) invertible. This includes a double root, on which
testing just the geometric point would lose one equation.

\medskip\noindent\emph{Pairs at the boundary.}
Let \(\Gamma\) be the closure in
\(\Spec L\times_D\mathbb P^m_D\) of the graph of
\([w_1:\cdots:w_m:k]\) on \(\Spec B\). Write
\(\partial\Gamma=\Gamma\cap V(Y)\).
Each reduced component of the graph closure is birational to a
component of \(\Spec L\) meeting \(Y\ne0\). On any nonempty affine
chart of the reduced component we have a finite type inclusion of
Noetherian domains inducing the same fraction field. The height
inequality \cite[Tag 02IJ]{Stacks} bounds its dimension by \(d\).
The boundary misses every generic point, so
\(\dim\partial\Gamma\le d-1\). No catenarity is required.
For a quasi-finite morphism one may simply contract chains of points,
since a strict specialization cannot lie in a single fiber.

In homogeneous coordinates \([W_1:\cdots:W_m:K]\), impose
\[
 W_i+(s_i+t_iY)K=0\qquad(1\le i\le m).
\]
For each specialization, properness of projection to \(\Spec L\)
ensures that the image of this closed set contains the closure of the
affine cut. At a boundary solution \(K=0\) would make every homogeneous
coordinate zero. Thus \(K\ne0\) and the equations
determine \(s_i=-W_i/K\). Pair it with a common affine zero over the
same base point. There \(Yk\) is invertible, so the equations determine
each \(t_i\) as well. The incidence is a graph over an open subset of
\(\partial\Gamma\times_D\Spec B\), quasi-finite over the boundary
since \(B=L[1/Y]\) and \(L\) is finite over \(D\). Its dimension is
at most \(d-1\). Two points over the same prime give a pair after a
common field extension. Excluding this incidence therefore suffices
for (3), even if the proper image contains extra boundary points.
In particular it excludes the collision in Example~\ref{collision}.

\medskip\noindent\emph{Specializing over a local base.}
Every point of each incidence lies over a prime strictly below \(\n\),
including in the third incidence because of the affine member of the
pair. At each step choose the next parameter in \(D\) avoiding its
values at the finitely many generic points of the current incidences.
Indeed choose \(x\in\n\) outside the contractions of those points by
prime avoidance. Its positive powers are distinct modulo each
contraction, since \(x\) remains a nonzero nonunit in the local domain
quotient. Each generic point forbids at most one exponent. Thus each
step cuts every surviving component properly, and empty incidences
impose no conditions. After \(2m\) steps the first dimension is at most
\(d-1-m\), and \(2m>d-1\) makes both bad incidences empty.
This proves the three assertions also for a finite residue field.

\medskip\noindent\emph{The conductor.}
If \(C=0\), the last slot is redundant after lifting the changes in
\eqref{choices}. Assume \(C\ne0\). Let \(L_0=\im(L\to C)\),
so \(\Spec L_0\) is the scheme-theoretic closure and \(L_0[1/Y]=C\).
For \(\p\) in the image of \(\Spec C\), condition (3) puts \(Y\)
outside every maximal ideal of the finite fiber of \(L_0\) at \(\p\).
Thus \(Y\) is a unit even before taking the reduction of that fiber.
The fiber agrees with that of \(C\), so by (2) it is spanned by \(1\).
Nakayama's lemma applied to the finite cokernel over \(D_\p\)
gives surjectivity of \(D_\p\to(L_0)_\p\).

Set \(\mathcal N=L_0/\im D\) as a finite \(D\)-module and let
\(\mathfrak f=\operatorname{Ann}_D\mathcal N\). Although \(\mathcal N\) need
not be an \(L_0\)-module, we have \(\mathfrak f L_0\subset\im D\).
A prime of \(L_0\) missing \(Y\) contracts to a prime at which
\(\mathcal N\) vanishes. By finiteness some element of
\(\mathfrak f\) misses that prime. Hence
\(Y\in\sqrt{\mathfrak f L_0}\), so for some \(b\)
\begin{equation}\label{conductor}
 Y^b L_0\subset \mathfrak f L_0\subset\im D.
\end{equation}
Writing \(k=x/Y^r\) in \(C\), with \(x\in L_0\), take \(N=r+b+1\).
Then \(Y^N k=Y^{b+1}x\) belongs both to the base image by
\eqref{conductor} and to the maximal ideal of the nonzero local
ring \(L_0\). It has a representative \(c_0\in\n\).

\medskip\noindent\emph{Regularity and elementary moves.}
Let \(J_0=\ker(D\to C)\). Integrality gives
\[
 \dim D/J_0=\dim L_0\le 1+\dim C\le d-m.
\]
Here is a proof of the middle inequality that works without
catenarity. The element \(Y\) is regular on \(L_0\) by injection
into \(C\). Pass to a local domain component of maximal dimension
\(l\), on which \(Y\) is a nonzero nonunit. Choose \(l-1\) elements
of its maximal ideal successively, avoiding all nonmaximal minimal
primes of the preceding ideal and of that ideal plus \((Y)\).
The latter ideal is then primary to the maximal ideal, since its
initial quotient has dimension at most \(l-1\). A minimal prime of
the former ideal has height at most \(l-1\) by the height theorem,
so is nonmaximal and misses \(Y\). Descending through minimal primes
of the preceding ideals inside it gives a strict inclusion at each
step by avoidance. This chain of length \(l-1\) survives inversion
of \(Y\). For \(l=1\) the empty choice of elements suffices.

Choose \(c\in c_0+J_0\) outside the minimal primes of \(D\) of
quotient dimension \(d\) and, when \(p\) is prescribed, the minimal
primes over \((p)\) of quotient dimension \(d-1\). None contains
\(J_0\) since \(m\ge2\). Among the inclusion-maximal primes on this
list, for each one containing \(c_0\) choose an element of \(J_0\)
outside it and inside the others, as in Lemma~\ref{sr}. Adding
their sum to \(c_0\) avoids the entire list and stays in \(\n\).
This gives the bounds since \(\dim D/p\le d-1\) for regular \(p\).
In the Cohen--Macaulay case these bounds say that \(c\), or \(c,p\),
is part of a system of parameters, hence a regular sequence.

Make the changes \eqref{choices} on the tail over \(B\). Scale the
last slot by \(Y^N\) and the first modified slot by \(Y^{-N}\), an
elementary diagonal change. The modified middle entries still generate
the same ideal, so their multiples change the last slot to \(c\).
We lift the elementary word to \(D[T]\), which does not require
lifting \(Y\) as a unit. Only the last slot is then corrected by a
multiple of \(f\). Thus the middle slots stay in \(I[T]\) under the
relative hypothesis, with no such requirement on \(c\).
\end{proof}

\section{Stable alternating forms and triples}\label{forms}

The cut leaves a triple on a possibly singular divisor. We first
ask what equality of its alternating symbols gives in size four.
Changes of basis for a form are written on columns as \(P\dual MP\).
For the standard \(J\), this convention and the row convention define
the same symplectic group since \(J^{-1}=-J\). Without size subscripts
\(\SL,E,\Sp,\ESp\) denote the stable groups.
Let \(\WE(B)\) denote the elementary symplectic Witt group of a ring
\(B\). We use invertible alternating matrices of Pfaffian one, modulo
elementary congruence after adjoining standard planes. The sum is
orthogonal sum \cite[\S5]{SV}. Write
\[
 F:\WE(B)\longrightarrow\SK_1(B),\qquad
 H:\SK_1(B)\longrightarrow\WE(B)
\]
for the matrix class and the class of \(G\dual JG\), respectively.
Here \(\SK_1\) is the kernel of the determinant on stable \(K_1\),
and \(G\) is a determinant-one representative in even size. Both maps are
additive by block sum. Stable elementary normality makes \(H\)
well defined. In fact for a form \(M\) and \(P\in\SL\) of its size,
\begin{equation}\label{congr}
 [P\dual MP]=[M]+H([P]).
\end{equation}
Adjoin a standard form of the same size and use the elementary
matrix \(\diag(P^{-1},P)\) to move the change of basis from the first
summand to the second. In particular a symplectic \(P\) contributes
zero.

For \(v=(a,b,h)\in\Um_3(B)\) choose \(ax+by+hz=1\).
The Vaserstein symbol \(V(v)\) is the class of
\begin{equation}\label{M}
 M(v)=\begin{pmatrix}
 0&a&b&h\\
 -a&0&z&-y\\
 -b&-z&0&x\\
 -h&y&-x&0
 \end{pmatrix}.
\end{equation}
Rao and van der Kallen \cite[Lemma~2.1]{RVK} deduce surjectivity
from elementary transitivity in lengths at least five, and bijectivity
when in addition \(\SL_4(B)\cap E(B)=E_4(B)\).
Under the polynomial hypotheses below, cancellation of planes retains
the stable linear class of the change of basis. Compare
\cite[Lemma~5.6]{SV} and \cite[Lemma~3.5]{Syed}.
In dimension three this distinction between
stable elementarity and membership in \(E_4(B)\) will matter.

\begin{prop}\label{triples}
The symbol is independent of the dual and invariant under \(E_3(B)\).
If \(B=S[T]\) with \(S\) local of dimension at most three, then
\[
 V:\Um_3(B)/E_3(B)\longrightarrow\WE(B)
\]
is surjective. Equal symbols give a congruence of their matrices by
an element of \(\SL_4(B)\cap E(B)\). If \(\dim S\le2\), the symbol
is bijective.
\end{prop}

\begin{proof}
A difference of duals belongs to the kernel of \(v\). By exactness
of the split Koszul complex on \(v\), the corresponding change in
the lower block of \eqref{M} is \(v\dual t-t\dual v\) for a row \(t\).
These changes are elementary congruences adding multiples of the
first vector to the last three. An elementary change among the last
three vectors acts on \(v\) by that change, and the new lower block
supplies a dual by the Pfaffian formula.

Conversely an elementary congruence in size four changes the triple
only within its elementary orbit. The remaining case adds a multiple
of a later vector to the first. If \(r\) is the corresponding row
of the lower block and \(u=(x,y,z)\dual\), then \(ru=0\), \(vu=1\),
and the new triple is \(v(I+\lambda ur)\). The matrix
\(I+Z\lambda ur\) is elementary after localization at each maximal
ideal of \(B\). Indeed \(u\) is a unimodular column, locally an
elementary translate of a coordinate column, and the corresponding
coordinate of the transformed \(r\) is zero. Suslin's elementary
local-global principle \cite[Theorem~3.1]{Suslin} applies at size three since the
matrix starts at \(I\). Specialize \(Z=1\).

Now assume \(B=S[T]\) as in the proposition. Then \(\sr(B)\le4\)
by Lemma~\ref{sr}. In a form of size at least
six, make the first row with its initial zero suppressed a coordinate
row, by elementary transitivity in length at least five. Clear the
partner by elementary congruences and split off a standard plane.
Repeating leaves size four, where the Pfaffian condition gives exactly
\eqref{M}. A standard plane may always be added at the start.

For equal symbols choose a stabilized elementary isometry, with
standard planes first. We align the image of the first source plane
in the target. Write its first vector as \((a,b,w)\), with \(w\)
in a free alternating space of rank at least four. This rank bound
permits both shortenings below. First shorten away \(b\), choosing
\(\lambda,v\) so that \((a+\lambda b,w+bv)\) is unimodular. The first
shear in \eqref{shears} has the extra term
\(\psi(v,w)=\psi(v,w+bv)\), in the ideal of the new tail. Hence the
new \(a,w\) together are still unimodular. Shorten away this \(a\)
by the second shear to make \(w\) unimodular. Perfection gives a
\(v\) with \(\psi(v,w)=1-a\). The first shear with \(\lambda=0\)
now makes \(a=1\). The second shear with \(v=-w,\lambda=-b\)
clears the tail and \(b\), and the first aligns the partner.
These corrections are elementary as linear maps. The aligned isometry
is the identity on the plane, so restriction to its perpendicular
keeps the same stable linear class. Iteration gives a congruence
by an element of \(\SL_4(B)\cap E(B)\). For \(\dim S\le2\) the
stability bound of Section~\ref{prelim} puts this element in \(E_4(B)\).
The converse calculation above then gives injectivity.
\end{proof}

\subsection{Linear transfer and powers}
We give the calculation because the distinction between \(V\)
and \(FV\) matters in residue characteristic two. For a unimodular
pair \((a,b)\), write \([a,b]_1\) for the stable class of any
determinant-one completion. Two second rows differ by a multiple of
the first. We recall why this symbol is multiplicative in either
entry with the other fixed, using additive notation for \(K_1\).

If \(b\) is regular and \(X,Y\) lift mutually inverse matrices over
\(B/b\), set
\[
 D_b(X,Y)=
 \begin{pmatrix}X&bI\\(YX-I)/b&Y\end{pmatrix}.
\]
After inverting \(b\), interchange the block columns and eliminate
against \(bI\). The remaining block is \(-I/b\), whose sign cancels
the sign of the interchange. Regularity descends determinant one to \(B\).
Changes \(X\mapsto X+bZ\) and \(Y\mapsto Y+bZ\) are elementary block
column and row operations, respectively. An invertible lift gives
class zero by taking its inverse for the other lift, since the diagonal
blocks are then \(X,X^{-1}\). The construction respects block sums
and adding an identity block does not affect the class. For invertible
\(U,V\) downstairs, \(U\oplus U^{-1}\) and
\(U\oplus V\oplus(UV)^{-1}\) are stably elementary, hence lift
invertibly after stabilization. The first sum gives the inverse law
and the second gives additivity on products. Since elementary
generators lift, the rule factors through a homomorphism
\(\tau_b:K_1(B/b)\to\SK_1(B)\).

In size one the construction gives \([a,b]_1\). To omit regularity of
\(b\), work first with two universal equations
\(ax+by=a'x'+by'=1\) over \(\Z\). The opens \(D(b)\) and \(D(aa')\)
cover their spectrum, and on the second open one eliminates \(x,x'\).
Thus \(b\) is regular in the universal ring and specialization proves
the product law. Interchanging the slots with one sign change is
elementary, and a unit in a slot gives zero class. This gives the
other product law.

For a regular \(b\), write \(bz+fx+gy=1\). Then
\begin{equation}\label{transfer}
 FV(b,f,g)=\tau_b([U\bmod b]),\qquad
 U=\begin{pmatrix}f&g\\-y&x\end{pmatrix}.
\end{equation}
Indeed change the sign of coordinate two on both sides of \(M(b,f,g)\).
The blocks are \(-bJ_2,U,-U\dual,zJ_2\). Interchange the block
columns and multiply the second block row on the left and the second
block column on the right by \(J_2\). This gives \(D_b(U,\adj U)\),
whose lower left block is \(-zI\) since \(\det U=1-bz\).
The two signs cancel in \(K_1\) and the other changes are elementary
stably. We obtain
\begin{equation}\label{linpower}
 FV(P_l(v))=lFV(v)\qquad(l\ge1).
\end{equation}
Indeed cycle an unpowered coordinate into the first slot \(b\).
Modulo \(b\) the first row of \(U\) is a unimodular pair. Powering
the chosen entry multiplies its \(K_1\)-class by \(l\) by the pair
law. Applying \(\tau_b\) proves the formula for regular \(b\).
In the universal integral row and dual algebra \(b\) is regular,
as is seen by eliminating a dual variable wherever a row entry is
a unit. Specialization proves \eqref{linpower} over any ring.

\subsection{Integral identities for powers and sums}

\begin{lemma}\label{power}
For any ring \(B\), \(v\in\Um_3(B)\), and \(l\ge1\),
\begin{equation}\label{even}
 V(P_{2l}(v))=lHF(V(v)).
\end{equation}
\end{lemma}

\begin{proof}
We seek a three-by-three representative of the matrix class whose
first row has square head. To create a unit pivot, change column
two of \eqref{M} to itself minus \(x\) times column
one plus \(h\) times column three minus \(b\) times column four.
It becomes \((a,1,-z,y)\dual\), with pivot \(ax+by+hz=1\).
Clear its pivot row and column
and remove them. The surviving determinant-one matrix has first row
\((a^2,b-az,h+ay)\). On the last two positions multiply on the right
by \(I+a(y,z)\dual(z,-y)\). This is stably elementary. For a column
\(u\) and a row \(r\) with \(ru=0\), the commutator of the upper
block shear with entry \(u\) and the lower one with entry \(r\)
is \(\diag(I+ur,1)\). The new tail is
\((b-a^2xz,h+a^2xy)\). Clear the errors using the first slot.
The completion \(G\) of \(P_2(v)\) so obtained has stable class
\([M(v)]\). The form obtained by congruence of \(J_4\) by
\(\diag(1,G)\) has first row \((0,P_2(v))\), proving the square
case. Applying it to \(P_l(v)\) and using \eqref{linpower} gives
\eqref{even}.
\end{proof}

\begin{lemma}\label{sum}
If \(h\) is regular and \((a,h,j),(1-a,h,j)\) are unimodular, then
\begin{equation}\label{weak}
 V(a,h,j)+V(1-a,h,j)=V(a(1-a),h,j).
\end{equation}
\end{lemma}

\begin{proof}
At the prime two we must compare the alternating forms themselves.
If \(h\) is a unit the triples are elementary. Otherwise we transfer
a symplectic matrix directly to an alternating form. For a lift \(X\)
of a symplectic matrix of size \(2r\) over \(B/h\), put
\[
 L_h(X)=\begin{pmatrix}
 -hJ&X\\ -X\dual&(J-X\dual JX)/h
 \end{pmatrix},\qquad J=J_{2r}.
\]
Its Pfaffian is \((-1)^r\), since after inverting \(h\) the
Schur complement is \(J/h\), and \(B\to B[1/h]\) is injective.
In the first block reverse the sign of the second vector of each
plane to normalize the Pfaffian. Subtract from its class the class
obtained for \(X=I\). This rule respects direct sums by reordering
whole pairs.

Changing \(X\) to \(X+hZ\) is congruence by the upper block shear
with entry \(JZ\). Right multiplication of \(X\) by a symplectic
\(G\) gives congruence by \(\diag(I,G)\), and left multiplication
by \(G\) gives congruence by \(\diag(G\dual,I)\).
These changes preserve the class by \eqref{congr}. Indeed the two
block matrices are symplectic in paired order and have zero \(H\)-class.
Conjugating by the sign normalization leaves their stable linear
classes unchanged. Thus either side admits any symplectic operation
downstairs which lifts symplectically. In size
two the normalized matrix for a lift with rows \((f,g),(-y,x)\)
is \(M(h,f,g)\), with \(z=(1-fx-gy)/h\).
The identity contributes zero. A different second row downstairs
amounts to a liftable shear. Changes of the lifts of \(f,g\) themselves
are also elementary on \((h,f,g)\).

Set \(d=1-a\) and work modulo \(h\). Complete \((a,t),(d,t)\)
in \(\SL_2=\Sp_2\) and take the direct sum. Add row three to row
one, with the inverse transpose operation on the partners. On the
right change the odd coordinates by
\((x_1,x_2)\mapsto(x_1+x_2,x_2)\), and the even ones dually.
Rows one and three are now
\[
 (1,t,d,0),\qquad(d,0,d,t).
\]
Subtract \(d\) times the first from the third, again with the dual
operation. The third row becomes \((0,-dt,ad,t)\).
The second shear of \eqref{shears}, with \(v=(-d,0)\) and
\(\lambda=-t\), takes these two rows to \(e\) and \((0,0,ad,t)\).
Write the partner of \(e\) as \((b,1,w)\). The tails \(u_3,u_4\)
of the last two rows form a symplectic basis. If
\(w=\lambda u_3+\mu u_4\), subtract \(\lambda\) times row three
and \(\mu\) times row four from row two, adding \(\mu\) and
\(-\lambda\) times row one to rows three and four, respectively.
Their first coordinates vanish by orthogonality. Clearing the
remaining first coordinate of row two splits off the standard plane.
These operations are symplectic shears with liftable parameters.
The second plane now gives \(V(h,ad,t)\). Take \(t=-j\) and use
the elementary signed interchange \((h,a,-j)\sim_E(a,h,j)\)
and its analogues.
\end{proof}

\section{Polynomial pencils and the image of the power map}\label{pencils}

Rao \cite[(2.1)--(2.3)]{Rao} linearizes an alternating form and
takes a root of a unipotent matrix to obtain powered triples on
a local surface when \(2k\) is invertible. Here we need division in
a group, compatible with reduction to any quotient of a local base.
The injectivity of \(F\) when \(2\) is invertible is due to Rao and
Swan, as recorded by Sharma \cite[Corollary~3.0.3]{Sharma} with
reference to \cite[Corollary~4.3]{GR}. We give the argument,
keeping the matrix and form classes separate for the calculation at two.

\begin{lemma}\label{pencil}
Let \(S\) be local, with no dimension restriction. Every class in
\(\WE(S[T])\) has a representative
\begin{equation}\label{nil}
 JD,\qquad D=I+TN,\qquad N\dual J=JN,\qquad
 JN\text{ alternating},\qquad N\text{ nilpotent over }S.
\end{equation}
If \(2\in S^\times\), \(F\) is injective on \(\WE(S[T])\) and
\(HF(w)=2w\). For each positive integer \(k\) invertible in \(S\)
with \(2\) also invertible, multiplication by \(k\) on \(\WE(S[T])\)
is an automorphism.
\end{lemma}

\begin{proof}
At \(T=0\), symplectic splitting over a local ring brings the form
to \(J\). The change has determinant one by the Pfaffian and hence is
elementary. For degree \(b\ge2\) write the leading coefficient as
\(U-U\dual\) by taking the strictly upper triangular part.
Let \(M_0\) be the lower-degree part and write
\[
 K=\begin{pmatrix}0&I\\-I&0\end{pmatrix},\quad
 L=(TI\ \ T^{b-1}U),\quad
 \mathcal M=\begin{pmatrix}M_0&L\\-L\dual&K\end{pmatrix}.
\]
Here the new coordinates are understood in paired order, with the
columns of \(L\) permuted accordingly. Elementary block elimination
splits off the new standard planes since
\(M_0+LK^{-1}L\dual=M_0+T^b(U-U\dual)\).
The degree drops even for \(b=2\), and the constant term is standard
in paired order. Iteration gives \eqref{nil}, allowing \(N=0\).
The polynomial inverse of \(I+TN\) coincides with its formal
geometric series, so \(N\) is nilpotent. Each \(JN^i\) is alternating,
being a congruence
by \(N^{\lfloor i/2\rfloor}\) of \(J\) or \(JN\).

For \(k\in S^\times\) a positive integer, comparison of successive
coefficients gives a unique constant-one \(k\)-th root of \(1+X\)
in \(S[[X]]\), dividing only by \(k\). Substituting \(TN\) gives
a polynomial matrix \(Q\) with \(Q^k=D\), \(Q\dual J=JQ\) and
\(JQ\) alternating. We have \(\det Q=1\), since \(\det D=1\) and
the constant-one \(k\)-th root of \(1\) is unique. If \(2\) is a unit,
\(\Pf(JQ)=1\) by the same uniqueness for squares.

We give the scalar argument on
\(\NK_1(S)=\ker(K_1(S[T])\xrightarrow{T=0}K_1(S))\) explicitly.
It is the companion matrix calculation behind the big Witt action
\cite[Exercises II.7.18 and III.3.7]{WeibelBook}. Each element is
represented by \(I-TU\) with \(U\) nilpotent. Indeed normalize an
invertible polynomial matrix to constant term \(I\) by its constant
inverse, of trivial class. To reduce degree \(b\ge2\), replace
\(M_0+T^b M_b\) by
\[
 \begin{pmatrix}M_0&TI\\-T^{b-1}M_b&I\end{pmatrix}.
\]
Elementary elimination recovers the original matrix and an identity
block. The formal inverse again proves nilpotence in degree one.

Suppose \(k[I-TU]=0\). Choose \(s\ge1\) with \(U^{s+1}=0\), and
truncate the constant-one \(k\)-th root of \(1-X\) at degree \(s\)
to obtain \(q(X)=1+q_1X+\cdots+q_sX^s\). Thus \(q(TU)^k=I-TU\).
Let \(C_q\) have ones on the subdiagonal, last column
\((-q_s,\ldots,-q_1)\dual\) and other entries zero. The ring map
\(S[T]\to M_s(S[T])\) sending \(a\in S\) to \(aI_s\) and
\(T\) to \(TC_q\) induces an endomorphism of \(K_1(S[T])\).
Expanding blocks sends an elementary generator to a block shear and
stabilization to adjoining \(I_s\). The image of \([I-TU]\) is
\([I-C_q\otimes TU]=[q(TU)]\). Indeed, ordering by companion
indices and clearing the subdiagonal blocks \(-TU\) from the top
leaves identity pivots and last diagonal block \(q(TU)\). The pivot
columns clear the rest of the last column. Applying this one
endomorphism to the given relation, then using the matrix power, gives
\[
 0=k[q(TU)]=[I-TU].
\]
This proves injectivity of multiplication by \(k\) over \(S\) and
over each quotient, including nonreduced quotients. The same root
also gives surjectivity.

For \(2\in S^\times\), take \(k=2\) above. The standard \(J\) is
elementary. If \(F([JD])=0\), then \(2[Q]=[D]=0\), with
\([Q]\in\NK_1(S)\) since \(Q(0)=I\). Hence \(Q\) is stably
elementary and \(Q\dual JQ=JD\), proving injectivity of \(F\).
Also \(F(HF([JD]))=2[D]\), since \(D\dual=JDJ^{-1}\).
This proves \(HF=2\). For general invertible \(k\) with \(2\)
invertible, \(kF([JQ])=F([JD])\), proving surjectivity on forms.
Injectivity follows from that on \(\NK_1(S)\), since every class
of a form has matrix class in this kernel.
\end{proof}

\begin{prop}\label{images}
Let \(S\) be local of dimension at most three with residue
characteristic \(p\), and put \(W=\WE(S[T])\). For \(l\ge1\) the
set of symbols \(V(P_{2l}(v))\) for \(v\in\Um_3(S[T])\) is
\(lHF(W)\). In particular the images are
\begin{equation}\label{imagesEq}
\begin{array}{c|ccc}
 &6\in S^\times & p=3 & p=2\\ \hline
 P_{12}& W & 3W & 2HF(W)\\
 P_{24}& W & 3W & 4HF(W).
\end{array}
\end{equation}
If \(2l\) is invertible and \(V(v)\) vanishes over \((S/I)[T]\),
the equation \(V(P_{2l}(w))=V(v)\) has a solution with \(V(w)\)
vanishing over \((S/I)[T]\).
\end{prop}

\begin{proof}
The general formula follows from Proposition~\ref{triples} and
Lemma~\ref{power}. When \(2\) is invertible the image is \(2lW\)
by Lemma~\ref{pencil}. At \(3\), multiplication by \(4\) and \(8\)
is invertible, giving \(12W=24W=3W\). When
\(2l\) is a unit, division by \(2l\) commutes with reduction, by
injectivity over the quotient for a proper ideal \(I\), with the
unit ideal case immediate.

At \(2\), use the cubic root \(Q\) in the proof of
Lemma~\ref{pencil}. We still have \(\det Q=1\), and
\(Q\dual(JQ)Q=JD\) implies \(\Pf(JQ)=1\) without division by two.
Since \(3F([JQ])=F([JD])\), we get \(3HF(W)=HF(W)\).
\end{proof}

On a local surface the bijection in Proposition~\ref{triples} turns
membership in \eqref{imagesEq} into elementary equivalence to a
powered triple. Over a threefold equality of symbols gives only
a stably elementary congruence in size four. We next lift that
congruence using a fifth coordinate.

\section{Five entries and the comparison after appending a constant}
\label{appendsec}

We use Suslin's factorial theorem \cite[Theorem~2]{factorial} in the following
form. For a unimodular row of length \(j\ge2\), raising one entry
to the \((j-1)!\)-th power gives a completable row. This also holds
for any positive multiple of \((j-1)!\), by first taking a power of
that entry. An invertible completion can be made determinant one by
rescaling another row. In length two this is just the B\'ezout identity.

For a four-dimensional Noetherian local ring with \(6\) invertible,
\(4!\) is a unit. Rao's reduction \cite[Theorem~1 and (2.4)]{Rao}
followed by the factorial theorem gives the next assertion. The
two-cut proof below also identifies the surface test at \(2\) and \(3\).

\begin{prop}\label{five}
If \(D\) is a local ring of dimension at most four with
\(6\in D^\times\), every unimodular row of length five over \(D[T]\)
completes in \(\SL_5(D[T])\).
\end{prop}

\begin{proof}
In dimension at most three use Lemma~\ref{sr}. In dimension four
apply Lemma~\ref{cut} with \(m=3\), giving a constant \(c\) with
\(\dim D/c\le3\) unless the row is elementary. Modulo \(c\), the
remaining four-row is elementary in dimension at most two. In
dimension three normalize the shorter row again and apply the same
lemma with \(m=2\). This gives a constant \(b\) with
\(\dim D/(c,b)\le2\) unless the row is elementary. The elementary
word lifts and multiples of \(c\) correct the entries. In the
elementary case a slot equal to \(1\) modulo \(c\) can thus be made
exactly \(1\). Otherwise we have a triple \(v\) over \(S[T]\),
\(S=D/(c,b)\), with \(b,c\) appended
to its lifts.

Propositions~\ref{triples} and~\ref{images} give
\(v\sim_E P_{24}(w)\) over \(S[T]\). Lift the elementary word,
then use the last two slots to choose the first three entries exactly
as \(P_{24}(\lift w)\). The unpowered row
\((\lift w,b,c)\) is unimodular by reduction. Since \(24=4!\),
Suslin's theorem applies.
\end{proof}

It is essential here that Proposition~\ref{five} applies to the
possibly singular double \(D_c\). Its use is linear in size five.
In the symplectic lifting argument the extra coordinates always come
in pairs, and size six is already in the elementary range.

\begin{lemma}\label{pairing}
For any local \(S\) of dimension at most three and
\(B=S[T]\), two unimodular triples can be changed independently by
elementary operations to
\[
 (a,h,j),\quad (1-a,h,j)\qquad\text{with \(h\) regular in \(B\)}.
\]
\end{lemma}

\begin{proof}
Joint shortening lets us make the two heads complementary,
as in \cite[Lemma~3.2]{vdKE}.
Write the given triples as \((x,b_1,b_2)\) and \((y,d_1,d_2)\). The row
\((b_1,b_2,d_1,d_2,xy)\) is unimodular, as one sees modulo any
maximal ideal. Since \(\sr(B)\le4\), we may add multiples of \(xy\)
to the four tail entries to make them jointly unimodular. These are allowed
operations on the separate triples. Adjust the two heads by their
respective tails so that they sum to one. For each tail position
choose a common value congruent to the two entries modulo their
respective heads by the Chinese remainder theorem. The heads are
comaximal, and additions from them implement the change.

The product triple \((a(1-a),h,j)\) is unimodular by reduction at
each maximal ideal. Add multiples of \(j\) and \(a(1-a)\) to \(h\)
to avoid the maximal members of the finite set of associated primes
of \(B\). For each of these primes containing \(h\), one of the two
generators lies outside it. Multiply that generator by a coefficient
in all the other listed primes and outside this one, then sum the
choices. Both heads divide \(a(1-a)\), so the same change is
available on each triple. This avoids every associated prime,
including the embedded ones, and makes \(h\) regular.
\end{proof}

Fix a local ring \(R\) of dimension at most four, \(c\in\m_R\),
\(A=R[T]\) and \(B=(R/c)[T]\). For \(v=(a,b,h)\in\Um_3(B)\) with
dual \((x,y,z)\), put \(v^-=(-x,b,h)\) and
\(\alpha(v)=[(\lift v,c)]\in\Um_4(A)/E_4(A)\).
The appended row is unimodular by reduction modulo \(c\).
This class is independent of lifts, since differences are multiples
of \(c\), and elementary changes of \(v\) lift. We have
\begin{equation}\label{opposites}
 V(v^-)=-V(v),\qquad \alpha(v^-)=-\alpha(v).
\end{equation}
For the second identity use the inverse formula of
Section~\ref{prelim}, since \(\lift a\lift x\equiv1\) modulo
\((\lift b,\lift h,c)\). For the first, reorder the basis of
\(M(v)^{-1}\) as \((e_2,-e_1,e_4,-e_3)\). This elementary change
gives \(M(v^-)\) with dual \((-a,y,z)\). To see that the inverse
matrix gives the negative class, put \(M=M(v)\). Congruence of
\(M\perp M^{-1}\) by the block matrix with diagonal blocks \(I\),
lower left block \(M\) and upper right block zero gives
\[
 \begin{pmatrix}0&-I\\I&M^{-1}\end{pmatrix}.
\]
An upper block shear with entry the negative of the strictly upper
triangular part of \(M^{-1}\) kills the lower right block. The
remaining signed permutation to standard paired order has
determinant one and is elementary. Both identities hold also at
\(2\) and \(3\).

Suppose \(\dim R/c\le3\). Given \(v,w\), choose representatives
\((a,h,j),(1-a,h,j)\) as in Lemma~\ref{pairing}. By their
\emph{product triple} we mean \(z=(a(1-a),h,j)\), with only the
heads multiplied. Lift the common tail identically and the heads
as exact complements. Then \eqref{wms} and \eqref{weak} give
\begin{equation}\label{twosums}
 \alpha(v)+\alpha(w)=\alpha(z),\qquad V(v)+V(w)=V(z).
\end{equation}
Thus for every residue characteristic the pairs
\[
 \Gamma_c=\{(V(v),\alpha(v)):v\in\Um_3(B)\}
       \subset \WE(B)\times\Um_4(A)/E_4(A)
\]
form a subgroup. The triple \(e\) gives zero, \eqref{opposites}
gives inverses, and \eqref{twosums} gives closure under addition.
It projects onto \(\WE(B)\) by Proposition~\ref{triples}.
To show that it is the graph of a homomorphism it suffices to
check the fiber over zero. No group law on the elementary orbits
of triples over \(B\) is needed.

\begin{theorem}[Appending a constant]\label{append}
Let \((R,\m)\) be local of dimension at most four with \(6\) invertible.
For \(c\in\m\) with \(\dim R/c\le3\) and \(B=(R/c)[T]\) there is a homomorphism
\begin{equation}\label{Phi}
 \Phi_c:\WE(B)\longrightarrow\Um_4(A)/E_4(A),\qquad
 V(v)\longmapsto[(\lift v,c)].
\end{equation}
The lift of the triple is arbitrary.
\end{theorem}

\begin{proof}
Consider the kernel of the first projection. If \(V(v)=0\),
Proposition~\ref{triples} gives \(M(v)=G\dual J_4G\) with
\(G\in\SL_4(B)\cap E(B)\). We only know elementarity after
stabilization. Proposition~\ref{five} applies to the local double
\(D_c\), even when \(c\) is a zero divisor. Proposition~\ref{lift}(2)
therefore gives a lift \(\lift G\in\SL_4(A)\). The invertible
alternating matrix \(\lift G\dual J_4\lift G\) has first row
\((0,v')\), where \(v'\) lifts \(v\). Its three entries already
generate \(A\). Thus \(c\) is redundant and \(\alpha(v)=0\).
The projection of \(\Gamma_c\) to
\(\WE(B)\) is an isomorphism, giving \eqref{Phi}.
\end{proof}

\begin{cor}\label{root}
Let \((R,\m)\) be local of dimension at most four with \(6\)
invertible. For any positive integer \(q\) invertible in \(R\), every
\(r\in\Um_4(A)\) is elementarily equivalent to \(P_q(u)\) for
some \(u\in\Um_4(A)\). If \(p\in\m\) is regular and
\(r\equiv e\bmod p\), then for every prescribed \(N\ge1\) the
root \(u\) may be chosen congruent to \(e\) modulo \(p^N\).
\end{cor}

\begin{proof}
Suppose first that \(q\) is even. An elementary row allows
\(u=e\). This covers dimensions at most
two. Otherwise use Lemma~\ref{cut} with \(m=2\), prescribing \(p\)
in the relative case. Write \(S=R/c\) and \(v\) for the resulting
triple over \(S[T]\). Proposition~\ref{images} gives
\(V(v)=V(P_q(w))\), and Theorem~\ref{append} gives equivalence
of the rows with \(c\) appended. Lifting \(w\) before taking its power
gives the first assertion.

In the relative case the initial scaling preserves \(e\bmod p\),
and Lemma~\ref{cut} keeps the two middle entries in \((p)\).
Thus \(v\equiv e\bmod p\) independently of \(c\). Its first entry is
a unit over \((S/p^N)[T]\) since \(p\) is nilpotent there.
The reduced triple is elementary, so Proposition~\ref{images} allows
us to choose \(w\) with zero reduced symbol. The cut gives
\(\dim S/p^N=\dim S/p\le2\), since the radicals agree.
By Proposition~\ref{triples} the reduced \(w\) is elementary. Lift
this elementary change and apply it to \(w\). By \eqref{even} the
powered symbol remains unchanged. Lift \(w\) to
\((a,b,h)\equiv(1,0,0)\bmod p^N\) over \(A\), lifting multiples
of \(p^N\) coefficientwise. Finally
\begin{equation}\label{adjust}
 (a^q,b,h,c)\sim_E(a^q,b,h,c(1-a^q)).
\end{equation}
The right side is \(P_q(u)\) with
\(u=(a,b,h,c(1-a^q))\equiv e\bmod p^N\).
Unimodularity follows since the ideal of the root contains that of
the powered row. The precision concerns the representative, with
no restriction on the elementary word. An odd unit exponent \(k\) works
by taking \(q=2k\) and squaring the first coordinate of the root.
\end{proof}

\section{A universal frame with prescribed stabilization}\label{field}

A frame over the prime field must meet two requirements. Its first
row must equal the powered row, and its stable symplectic class must
come from a single integral linear matrix. The second condition will
let us lift the evaluated frame across a possibly singular special
fiber.

For a ring \(k\) and rows \(X=(X_i),Y=(Y_i)\) of length four, let
\[
 U_k=k[X_1,\ldots,X_4,Y_1,\ldots,Y_4]/(X Y\dual-1),
 \qquad Q_7=\Spec U_k
\]
with base point \((e,e)\). For an invertible matrix \(g\) write
\(\mathcal H(g)=\diag(g,g^{-\mathsf t})\) in split order, reordered
in pairs for \(J\). This hyperbolization of a linear automorphism
takes values in the symplectic group. The map \(H\) in
Section~\ref{forms} takes a stable linear class to a class of forms.
We write \([D]_{\mathrm{Sp}}\) for the class of an actual symplectic
matrix modulo elementary symplectic matrices after adjoining planes.

\begin{theorem}\label{fieldlemma}
For each positive integer \(q\) divisible by \(12\) there is a
\(g_q\in\SL_4(U_{\Z})\) such that over every field \(k\) of
characteristic different from two there is a \(D_{k,q}\in\Sp_4(U_k)\)
with
\[
 eD_{k,q}=P_q(X),\qquad D_{k,q}(e,e)=I,\qquad
 [D_{k,q}]_{\mathrm{Sp}}=[\mathcal H(g_q\otimes k)]_{\mathrm{Sp}} .
\]
Conversely, over any such field a symplectic completion of
\(P_q(X)\) for \(q\ge1\) requires \(12\mid q\), even without the
last two conditions.
\end{theorem}

The factor \(2\cdot3!\) occurs in the Milnor quotient of
Asok--Fasel \cite[Proposition~3.2 and Lemma~7.2]{AFthree}, which
gives the obstruction below. For comparison, over a perfect field
of characteristic different from two the symplectic sequence contains
\[
 \pi_3^{\A^1}(\Sp_4)\xrightarrow{\varphi}\mathbf K_4^{MW}
 \xrightarrow{\partial}\pi_2^{\A^1}(\Sp_2)
 \longrightarrow\pi_2^{\A^1}(\Sp_4).
\]
Du \cite[(7.5) and Theorem~7.14]{Du} computes
\(\im\varphi=\ker\partial=6\Hyp\,\mathbf K_4^{MW}\), with
\(\Hyp\) the hyperbolic plane. The kernel of stabilization on
\(\pi_2^{\A^1}(\Sp_2)\) is the corresponding \emph{quotient}.
We will obtain the degree by rescaling a coordinate, independently
of this calculation. The extra information needed for lifting is
the common \(g_q\). The frames \(D_{k,q}\) may depend on the field.

\subsection{The field results used in the proof}
We work over a perfect field \(k\) of characteristic different from
two until the final extension of scalars. Write \([\, ,\,]_*\) for
pointed maps in the unstable \(\A^1\)-homotopy category and put
\(U(r)=\A^r\setminus\{0\}\), pointed at \(e\). Projection from
\(Q_{2r-1}\), pointed at \((e,e)\), to its first vector in \(U(r)\)
is an affine-space bundle. On \(X_i\ne0\) the equation determines
\(Y_i\) freely in terms of the remaining coordinates. We recall how
degree, stabilization and realization will be used.

\begin{enumerate}
\item The sphere description is
\(U(r)\simeq S_s^{r-1}\wedge\Gm^{\wedge r}\), where \(S_s^i\)
is the simplicial sphere. For \(r\ge3\) the space is
\((r-2)\)-connected and
\(\pi_{r-1}^{\A^1}(U(r))=\mathbf K_r^{MW}\).
For a pointed \(\A^1\)-connected target \(Z\) and \(i>0\),
maps out of \(S_s^i\wedge\Gm^{\wedge j}\) give
\((\pi_i^{\A^1}Z)_{-j}(k)\). Evaluation at the field loses no
information under sheafification since every Nisnevich cover there
has a section. Each contraction lowers the Milnor--Witt index by one.
See \cite[Theorems~6.13 and~6.40, Corollary~6.43]{Morel} and
\cite[Theorem~2.2, Lemma~2.7 and Proposition~2.9]{AFsphere}.
For the geometric presentation lemma over finite fields see
\cite[Theorem~1.1]{HK}. In particular \(Q_7\) has three simplicial
suspensions and four multiplicative factors. Applying \(\Sigma_s\)
increases only the former number.
\item Morel's degree identifies the additive group
\([Q_7,U(4)]_*=[U(4),U(4)]_*\) with the Grothendieck--Witt ring
\(\GW(k)\), with composition given by multiplication. If
\(\Hyp=\langle1\rangle+\langle-1\rangle\), then
\begin{equation}\label{degree}
 \deg(P_{2l})=l\Hyp,\qquad b\Hyp=\rank(b)\Hyp\quad(b\in\GW(k)).
\end{equation}
The first-coordinate power \(P_q\) acts on the universal symbol
\([X_1,X_2,X_3,X_4]\) by the sum of the forms
\(\sum_{i=0}^{q-1}\langle(-1)^i\rangle\)
\cite[Lemma~3.14 and Corollary~6.43]{Morel},
\cite[Remark~4.11]{AFsphere}. This has rank \(q\) also for odd
\(q\), when one copy of \(\langle1\rangle\) is left over.

One can also read the even formula from the local pairing
\cite[Main Theorem]{KW}. The map on the cofiber of
\(U(4)\hookrightarrow\A^4\) is the suspension of the punctured-space
map and has the same degree. The only zero is the origin.
In \(k[x]/(x^{2l})\) the distinguished socle element is \(x^{2l-1}\)
by \(x^{2l}=x\cdot x^{2l-1}\). Extracting that coefficient in a
product gives the anti-diagonal form with ones, even if the
characteristic divides \(2l\). At a simple zero the same formula
gives degree \(\langle\det\rangle\) for a linear automorphism fixing
\(e\). Finally a scalar multiple of a hyperbolic plane is hyperbolic,
giving the second identity by additivity, also for virtual forms.
The symbol description commutes with field extension.
\item The standard inclusions give pointed fiber sequences
\begin{equation}\label{towers}
 \begin{aligned}
 \SL_j&\longrightarrow\SL_{j+1}\longrightarrow U(j+1),\\
 \Sp_j&\longrightarrow\Sp_{j+2}\longrightarrow U(j+2)
                  \qquad(j\text{ even}).
 \end{aligned}
\end{equation}
For the linear groups the quotient records a vector with a dual,
and for the symplectic groups it records a pair of pairing one.
In either case the stabilizer acts on the complementary block.
Completing the pair locally gives a Zariski splitting of the torsor.
The projection to the first vector is the affine-space bundle above.
Transposition takes the first-column maps in
\cite[Theorem~2.1 and Proposition~2.2]{AFthree} to our first-row
maps. We use transposition as a pointed map of spaces respecting
block inclusions, although it reverses products.

To check the field hypotheses, let \(H\subset G\) be one of these
inclusions. The homotopy fiber of \(B_{\mathrm{Nis}}H\to
B_{\mathrm{Nis}}G\) over the trivial torsor classifies reductions
with a trivialization of the induced \(G\)-torsor. Local splitting
identifies it with \(G/H\). Apply \cite[Theorem~2.2.5]{AHW2} to
this fiber sequence and to the path fibrations of both classifying
spaces. In each case the base satisfies affine Nisnevich excision
by descent. Its components on smooth affines are the corresponding
\(H^1_{\mathrm{Nis}}\) sets, invariant under adjoining a variable
by \cite[Theorem~2.4]{AHW3} for split isotropic reductive groups
over any field. Thus the sequences survive \(\A^1\)-localization.
The path fibrations identify the localized loops with the localized
groups, giving \(H\to G\to G/H\) with the quotient map as above.
This applies to the linear tower from size four to eight and the
symplectic steps from four to six to eight, including over finite fields.
\item Unpointed maps from a smooth affine scheme to these groups
and quadrics in the homotopy category are represented by morphisms,
with equality given by chains of polynomial homotopies. Indeed
the affine representability theorem \cite[Theorem~2.4.2]{AHW2}
and its arbitrary-field form \cite[Theorem~2.6]{AHW3} apply to the
closed inclusions of split isotropic groups here. The quotients
exist and the torsors split Zariski locally. The preceding invariance
holds for both groups. For a group use \((G\times G)/G\) with
diagonal subgroup, and for \(Q_7\) use \(\SL_4/\SL_3\). We will
realize row homotopies on this affine quadric.

The equation \(XY\dual=1\) makes \(U_k\) smooth over \(k\).
For the split groups \(\Sp_4,\Sp_8\) the isotropic ranks are two
and four. The opposite Borel radicals generate the elementary
symplectic subgroup. By Stavrova \cite[Theorem~1.1]{Stavrova},
over the regular algebra \(U_k\) both evaluations at zero and one
on this quotient invert the constant inclusion. Polynomial paths
therefore preserve the elementary symplectic class. We make no such
invariance assumption on a singular fiber.
\end{enumerate}

\subsection{The integer carried by a first row}

\begin{lemma}\label{integer}
Over a perfect field of characteristic different from two, the
homomorphism
\[
 \rho:[Q_7,\SL_4]_*\longrightarrow\Z,\qquad
 \rho(f)=\rank\deg(ef)
\]
vanishes on the kernel of stabilization to \([Q_7,\SL_8]_*\).
\end{lemma}

\begin{proof}
The functor \([Q_7,-]_*\) takes values in abelian groups since
\(Q_7\) is a multiple simplicial suspension. For a group target,
the suspension law and pointwise multiplication agree by interchange.
Postcomposition by any pointed map preserves the suspension law,
so first-row projection induces a homomorphism to the additive group
of \(\GW(k)\) under degree. The boundary from
\([\Sigma_s Q_7,U(r)]_*\) is additive as
well. Under suspension--loop adjunction it is postcomposition by
\(\Omega_s U(r)\to\SL_{r-1}\) on maps out of \(Q_7\).

Apply the pointed sequence of maps from \(Q_7\) to the linear tower
\eqref{towers}. Connectivity and four contractions give
\begin{equation}\label{KMW}
 [\Sigma_s Q_7,U(r)]_*=
 \begin{cases}
 (\mathbf K_5^{MW})_{-4}(k)=K_1^{MW}(k),&r=5,\\
 0,&r\ge6.
 \end{cases}
\end{equation}
Thus only the first stabilization can have a kernel, and that kernel
is the image of the first group in \eqref{KMW}. Extend scalars to
an algebraic closure \(\bar k\). The exact
sequence \cite[Proposition~2.6]{AFsphere}
\[
 0\longrightarrow I^2(\bar k)\longrightarrow K_1^{MW}(\bar k)
 \longrightarrow \bar k^\times\longrightarrow 0
\]
has zero first term since the fundamental ideal of the Witt ring
vanishes. Thus \(K_1^{MW}(\bar k)\simeq\bar k^\times\) is divisible
and its image in \(\Z\) is zero. Each element of the original kernel
maps into this kernel over \(\bar k\) with the same rank of its
degree. This suffices without injectivity under base change.
\end{proof}

\subsection{The Witt component of the degree}

Knowing the rank does not in general identify a quadratic degree.
Precomposing with \(P_2\) would remove the ambiguity, at the cost
of doubling the exponent. The prescribed stable class permits a
different argument.

\begin{lemma}\label{scaling}
Let \(k\) be perfect of characteristic different from two. Suppose
\(f\in[Q_7,\Sp_4]_*\) stabilizes to the class of
\(\mathcal H(g)\) for a pointed \(g\in\SL_4(U_k)\).
Then \(\deg(ef)\) is a multiple of \(\Hyp\).
\end{lemma}

\begin{proof}
The hypothesis is an equality of pointed homotopy classes after
symplectic stabilization, with \(\mathcal H(g)\) in size eight.
Let \(t\) be an indeterminate. Multiply \(X_2\) by \(t\) and
\(Y_2\) by \(t^{-1}\), fixing all other coordinates. This defines
a pointed automorphism \(s_t\) over \(k[t,t^{-1}]\).
We claim that
\[
 [g\circ s_t]=[g]\quad\text{in }K_1(U_k[t,t^{-1}]).
\]
Indeed \(K_0(U_k)=\Z\), generated by the free line. Projection to
\(U(4)\) induces an isomorphism on \(K\)-theory. It does so on
each \(X_i\ne0\) and every intersection by triviality of the bundle
and homotopy invariance, hence globally by Mayer--Vietoris
\cite[V.6.11.2 and V.6.13.2]{WeibelBook}. Here and in localization
we identify \(G\)-theory with \(K\)-theory by resolution on the
regular schemes in question. Localization at the origin
\cite[\S7, (1.1) and Proposition~3.2]{QuillenK} gives a surjection
\(\Z=K_0(\A^4_k)\to K_0(U(4))\), split by rank.
By the fundamental theorem for the regular ring \(U_k\)
\cite[V.6.3 and V.6.3.1]{WeibelBook}, the kernel of evaluation at
\(t=1\) on \(K_1(U_k[t,t^{-1}])\) is generated by \([t]\).
Its determinant \(t\) has infinite order. Our matrices agree at
\(t=1\) and have determinant one, proving the claim.

Pass to the perfect closure \(L\) of \(k(t)\) in positive
characteristic, and take \(L=k(t)\) in characteristic zero.
Choose a common finite stabilization in which the ratio
\((g\circ s_t)g^{-1}\) is an elementary word. Scaling the parameters
of that word by \(z\) gives a path \(E(z)\) from the identity to
the stabilized ratio. Put \(E_0(z)=E(z)|_{(e,e)}\).
Both \(E_0(0)\) and \(E_0(1)\) are the identity since \(g\) and
\(g\circ s_t\) are pointed. Thus \(E_0(z)^{-1}E(z)\) fixes the
base point for every \(z\) and has the same endpoints as \(E(z)\).
Multiplication on the right by the stabilized
\(g\) now joins the two linear maps through pointed maps.
Hyperbolization takes each added line to a standard plane.
Pulling the hypothesis back by \(s_t\) and using this path shows
that \(f_L\circ s_t\) and \(f_L\) agree after symplectic stabilization.
Each step from size four is injective on pointed classes by
\eqref{towers} and \eqref{KMW}, since the preceding term is
\([\Sigma_s Q_7,U(r)]_*=0\) for even \(r\ge6\). Thus they agree
in size four. Under projection \(s_t\) acts by a diagonal map of
determinant \(t\), so for \(b=\deg(ef)\) we obtain
\[
                 \langle t\rangle b_L=b_L.
\]

If the Witt class of \(b\) had a nonzero anisotropic representative
\(q\), the form \(q\perp(-tq)\) would be hyperbolic over \(L\).
An isotropic vector would already exist over \(k(u)\) with
\(t=u^a\), where \(a=1\) or a power of the odd characteristic,
since \(k\) is perfect and the vector uses only finitely many
coefficients. For a nonzero vector over \(k((u))\), divide its
coordinates by the least power of \(u\) occurring in them. The
resulting vector has nonzero residue, so anisotropy makes its value
under \(q\) a unit. Thus \(q\) remains anisotropic and its nonzero
values have even valuation. Those of \(-tq\) have odd valuation,
a contradiction. Consequently
\(b\in\ker(\GW(k)\to W(k))=\Z\Hyp\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fieldlemma}]
Take \(q=12\) and \(k\) perfect of characteristic different from
two. The integral row \(X\) has dual \(Y\). Suslin's theorem in
length four gives \(g\in\SL_4(U_{\Z})\) with first row \(P_6(X)\).
Since \(eg(e,e)=e\), multiplication on the left by \(g(e,e)^{-1}\)
makes \(g\) pointed without changing its first row. Over \(k\), the
class of \(\mathcal H(g)\) lifts successively from size eight to six
and then to \(f\in[Q_7,\Sp_4]_*\). Indeed \([Q_7,U(8)]_*\) and
\([Q_7,U(6)]_*\) vanish by connectivity in simplicial degree three
and contraction. Exactness of \eqref{towers} gives these lifts in
pointed homotopy classes. A matrix will be chosen only after its
first-row degree has been determined.

\medskip\noindent\emph{Computing the rank.}
Forget the symplectic structure. In \([Q_7,\SL_8]_*\) the class of
\(\mathcal H(g)\) is the sum of the stabilized classes of \(g\)
and \(g^{-\mathsf t}\). Interchanging blocks of size four is an even
permutation, and reordering four split pairs into adjacent pairs
uses six transpositions. The corresponding conjugations are pointed
homotopic to the identity by elementary paths over \(k\).
Writing \(\rho(f)\) for \(\rho(\mathrm{forget}(f))\),
Lemma~\ref{integer} therefore gives
\[
 \rho(f)=\rho(g)+\rho(g^{-\mathsf t}).
\]
To compare the two terms let \(u=eg,\ v=eg^{-\mathsf t}\). Then
\(uJ_4(vJ_4)\dual=uv\dual=1\), so \(u,vJ_4\) form a symplectic pair.
The row \((1-t)u+t vJ_4\) is unimodular over \(U_k[t]\),
since \(1-t,t\) are comaximal and the pair splits. Its value at the
base point is \((1-t,t,0,0)\). Let \(B(t)\) have first row
\((1-t,t)\) and second row
\((-1,1)+(1-2t)(1-t,t)\). Then \(\det B(t)=1\),
\(B(0)=I\), \(B(1)=J_2\). Multiply the path on the right by
\(\diag(B(t)^{-1},B(t)^{-1})\). This is a pointed path from \(u\)
to \(v\), so both contributions have rank six by \eqref{degree}.
Hence the first-row degree of \(f\) has rank twelve.

By Lemma~\ref{scaling} the degree is therefore \(6\Hyp\), exactly
\(\deg P_{12}\). Take \(g_{12}=g\).

\medskip\noindent\emph{Obtaining the exact row.}
We now forget base points. Affine representability supplies a matrix
\(D\in\Sp_4(U_k)\) representing \(f\) as an unpointed class.
In size eight its stabilization and \(\mathcal H(g\otimes k)\)
represent the same unpointed class, hence are joined by a finite
chain of polynomial homotopies. Stavrova's theorem at size eight
therefore gives
\([D]_{\mathrm{Sp}}=[\mathcal H(g\otimes k)]_{\mathrm{Sp}}\).

It remains to prescribe the first row without losing this equality.
Choose duals for \(eD\) and \(P_{12}(X)\). The resulting two maps
\(Q_7\to Q_7\) have equal unpointed classes, since projection to
\(U(4)\) is an equivalence and their projections agree by the degree
calculation after forgetting the points. Affine representability for
\(Q_7\) gives a chain of polynomial homotopies of these maps.
Projecting the chain gives unimodular rows joining \(eD\) to
\(P_{12}(X)\).

Consider one link \(u(z)\) with a frame \(B_1\) already chosen at
\(z=0\), beginning with \(D\). A polynomial partner of pairing one
splits off a plane. Its perpendicular complement is projective of
rank two and realizes \(u(z)^\perp/U_k[z]u(z)\). At zero it is
free by \(B_1\), independently of the chosen partner. The
equal-characteristic theorem and patching of Section~\ref{intro}
over the regular algebra \(U_k\) extend this free module along the
path. Rescaling one basis vector makes the pairing one. We obtain
a symplectic matrix \(B(z)\) with first row \(u(z)\). For
\(B_0=B(0)\) we have \(eB_1=eB_0\), hence \(eB_1B_0^{-1}=e\).
The path \(B_1B_0^{-1}B(z)\) starts at \(B_1\) and still has first
row \(u(z)\) throughout. Its endpoints have the same elementary
symplectic class by Stavrova's theorem at size four.

Repeating gives the exact row \(P_{12}(X)\). The endpoint evaluated
at \((e,e)\) fixes \(e\), and its inverse is elementary symplectic
over the field. Multiplying on the left by that inverse gives
\(D_{k,12}\) with the required normalization and stable class.
For \(q=12a\) precompose both matrices with the pointed integral
substitution
\[
 X\mapsto P_a(X),\qquad Y_1\mapsto Y_1^a,\qquad
 Y_i\mapsto\Big(\sum_{j=0}^{a-1}z^j\Big)Y_i\quad(i>1),
\]
where \(z=X_1Y_1\). The dot product is \(z^a+(1-z)\sum_{i=0}^{a-1}z^i=1\).
This pulls back the elementary symplectic word witnessing the stable
equality as well. For an imperfect field extend both the frame and
this word from its prime field.

\medskip\noindent\emph{Necessity.}
Pass to an algebraic closure and normalize any completion at the
base point as above. In the notation of \cite[\S3]{AFthree},
\(\mathbf S'_4\) is the cokernel of the projection
\[
 \pi_3^{\A^1}(\Sp_4)=\mathbf K_4^{Sp}
 \longrightarrow \mathbf K_4^{MW}\longrightarrow\mathbf K_4^M .
\]
Transposition identifies this first-column projection with the
first-row convention. Proposition~3.2 of \cite{AFthree} factors
the cokernel map through the natural epimorphism
\(\mathbf K_4^M/12\to\mathbf S'_4\). By Lemma~7.2 there, with
odd \(n=1\) and \(j=4\ge 2n+1\), this very map becomes an
isomorphism after four contractions. Contraction is exact
\cite[Lemma~7.33]{Morel}, as is evaluation at the field.
By \cite[Lemma~2.7 and Remark~2.8]{AFsphere} the contracted
Milnor quotient is \(\Z/12\). The map from
\(K_0^{MW}=\GW\) to \(K_0^M=\Z\) is rank. Thus the composite to
the cokernel is rank modulo twelve. A completed row lies in the
image of the symplectic projection and so has zero image there.
The symbol calculation of \eqref{degree} gives rank \(q\), proving
\(12\mid q\), also in characteristic three.
\end{proof}

\section{Lifting the frame to the local base}\label{frames}

Let \((R,\m)\) be local of residue characteristic \(p>0\), and put
\(A=R[T]\). For fields of characteristic different from two write
\(D_k=D_{k,12}\). The integral stable class gives a frame modulo
an odd prime by specializing identities from \(\F_p\). Pointedness
over \(\Q\) gives a second construction at a fixed precision, valid
even for \(p=2\) when \(p\) is a nonzerodivisor.

\begin{lemma}\label{rational}
For every prime \(p\) there is an integer \(N_p\ge1\), independent
of the base ring, such that \(P_{12}(u)\) has a symplectic completion
over \(A\) whenever \(p\) is regular in \(R\) and
\(u\in\Um_4(A)\) satisfies \(u\equiv e\bmod p^{N_p}\).
\end{lemma}

\begin{proof}
Fix polynomial representatives in \(\Q[X,Y]\) of the entries of
\(D_\Q\) once and for all. Choose \(N_p\ge1\) putting their finitely
many coefficients in \(p^{-N_p}\Z_{(p)}\), before choosing \(R\)
or \(u\). Integers prime to \(p\) are units in \(R\), and regularity
of \(p\) embeds \(A\) in the \(\Q\)-algebra \(A[1/p]\).
For a dual \(z\) of \(u\) put
\[
 z'=e+(1-u_1)z,\qquad u(z')\dual=1,\qquad
 z'\equiv e\pmod {p^{N_p}}.
\]
Each polynomial evaluated at \((u,z')\) differs from its evaluation
at \((e,e)\) by an element of \(A\), since every term of the
difference contains a coordinate difference divisible by \(p^{N_p}\).
The value at the base point is \(I\). Thus \(D_\Q(u,z')\) has
entries in \(A\). Its identities hold in \(A[1/p]\) and descend
by injectivity.
\end{proof}

Only a fixed finite precision is required. To see the distinction,
keep \(p\) regular as in Lemma~\ref{rational}. Then
\(\sum_{j=0}^{b-1}(pT)^j\) inverts \(1-pT\) modulo \(p^b\) for
every \(b\). These inverses are compatible, although \(1-pT\)
has no inverse in \(A\).

\begin{lemma}\label{prime}
Suppose \(p\) is odd and \(\dim R\le4\). For every
\(u\in\Um_4(A)\) there is \(G\in\Sp_4(A)\) with
\(P_{12}(u)G^{-1}\equiv e\bmod p\).
\end{lemma}

\begin{proof}
A dual \(z\) to \(u\) defines by reduction a map
\(U_{\F_p}\to A/p\). Under this map \(D_{\F_p}\) completes the
reduction of \(P_{12}(u)\). After adjoining finitely many planes
the evaluated frame differs from the reduction of
\(\mathcal H(g_{12}(u,z))\) by a finite word of elementary
symplectic operations. The integral matrix is already defined over
\(A\), and each parameter of the word lifts to \(A\).
Proposition~\ref{lift}(1) with \(I=(p)\) removes the added planes.
This works also for \(p=3\), without regularity of \(p\) or any
assumption on \(\SK_1(A)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sympmain}]
We first prove absolute completion. In residue characteristic zero
every nonzero integer is a unit. Corollary~\ref{root} with \(q=12\),
evaluation of \(D_\Q\) at the root and any dual, and
Lemma~\ref{transport} give the assertion. In positive residue
characteristic, invertibility of \(6\) forces \(p\ge5\).

\medskip\noindent\emph{Bases on which \(p\) is regular.}
For \(r\equiv e\bmod p\), choose a powered representative by
Corollary~\ref{root} with \(q=12\) and \(N=N_p\).
Lemmas~\ref{rational} and~\ref{transport} complete \(r\).
For an arbitrary row, take a representative \(P_{12}(u)\) by the
same corollary. Apply Lemma~\ref{prime} and the preceding case to
\(P_{12}(u)G^{-1}\). Multiplying the frame back by \(G\) and using
Lemma~\ref{transport} finishes absolute completion when \(p\) is
a nonzerodivisor.

For \(I=R\) the relative assertion is exactly the absolute one.
The double in that case is \(R\times R\). For a proper ideal \(I\)
the double \(D_I\) is local of the same dimension and \(p\) remains
a nonzerodivisor by \(D_I\subset R\times R\). Applying the absolute
result there to the paired row gives the relative frame \(H^{-1}G\)
of Section~\ref{prelim}.

\medskip\noindent\emph{Separating the torsion.}
For a general base Corollary~\ref{root} in its absolute form
and Lemma~\ref{prime} again reduce us to a row \(r\equiv e\bmod p\).
By Noetherianity we can choose \(b\ge1\) with
\[
 J=(0:p^b)=(0:p^{b+1})=\cdots .
\]
Then \((J:p)=J\) and \(J\cap p^bR=0\), since \(p^bx\in J\)
implies \(x\in(0:p^{2b})=J\). Modulo \(p^b\) the first entry of
\(r\) is one plus a nilpotent. It is a unit, so a full elementary
reduction lifts to a word over \(A\) taking \(r\) to a row
\(r'\equiv e\bmod p^b\). If \(J=R\) then \(p^b=0\) and \(r'=e\).
Otherwise \(p\) is regular on \(R/J\) by the colon equality.
The preceding relative result there completes \(r'\) by a matrix
congruent to the identity modulo \(p^b(R/J)\). Thus it agrees with
the identity over \(R/p^b\) on the common quotient in
\[
 R=(R/J)\times_{R/(J+p^bR)}(R/p^b).
\]
The intersection equality gives injectivity, and representatives
differing by a sum from \(J+p^bR\) have a common lift. Hence the
entries glue coefficientwise. The first row \(r'\) and the symplectic
identities hold in both factors, hence over \(A\). Transport undoes
the word, and multiplication back by \(G\) as above completes the
original powered representative.

Finally apply absolute completion to the double along any proper
ideal of \(R\) and use \(H^{-1}G\) again. The unit ideal needs only
absolute completion.
\end{proof}

\section{Cancellation and polynomial extension}\label{cancel}

The distinction between elementary congruence and isometry is
important over a singular base. For cancellation we only need an
isometry after adjoining standard planes. A square root gives one
even if the alternating symbol itself is nonzero.

\begin{theorem}\label{many}
Let \(D\) be Noetherian of dimension at most four, with
\(6\in D^\times\), and put \(B=D[T_1,\ldots,T_n]\), \(n\ge1\).
Every finitely generated stably free \(B\)-module is extended from
its evaluation at zero. If \(D\) is local, all such modules are
free. In this case every unimodular row of length \(j\ge2\)
completes in \(\SL_j(B)\), and for even \(j\) it completes in
\(\Sp_j(B)\). Both assertions hold relative to \(IB\) for every
ideal \(I\subset D\).
\end{theorem}

\begin{proof}
Over a local base \(R\) in one variable, put \(A=R[T]\).
Suppose \(P\oplus A^s\) is free with \(\rank P\ge3\) and \(s>0\).
In a free basis, projection onto the last summand is a unimodular
row of length \(\rank P+s\ge4\). Its completion identifies the
kernel \(P\oplus A^{s-1}\) with a free module. Such a completion
exists by Lemma~\ref{sr} in lengths at least six,
Proposition~\ref{five} in length five and Theorem~\ref{sympmain}
in length four. Descending in \(s\) gives freeness.

Rank zero is immediate by localization and stably free lines are free by taking
determinants. In rank two the same determinant argument gives a
trivialization of \(\bigwedge^2P\), hence a perfect alternating
form on \(P\), as one sees in local bases. Choose a free
stabilization with an even number of added vectors, grouping them
in standard planes. Rescaling one basis vector of the free total
space normalizes its Pfaffian.
By Lemma~\ref{pencil}, after further stabilization and elementary
congruence, the form is \(J(I+TN)\). Let \(Q\) be the constant-one
square root of \(I+TN\) constructed there. Since \(Q\dual J=JQ\),
\[
                  Q\dual JQ=J(I+TN).
\]
Thus there is an isometry
\(P\perp J_2^{\perp s}\simeq J_{2s+2}\) for some \(s\).
We need no elementary factorization of \(Q\).
For \(s\ge1\) take the image \(u\) of the first vector of one of
the added planes. Its partner shows that \(u\) is unimodular.
A symplectic completion identifies \(u^\perp/Au\)
with the standard space of rank \(2s\). On the left this quotient is
\(P\) with one fewer plane. In lengths at least six use
Lemmas~\ref{sr} and~\ref{transport}, and in length four use
Theorem~\ref{sympmain}. This cancels all the planes.

\medskip\noindent\emph{Induction on the number of variables.}
We prove freeness of finite stably free modules simultaneously
over all the local bases in the theorem.
For \(n>1\) write the variables as \(X,\mathbf T\) and let \(R(X)\)
be \(R[X]\) with all monics in \(X\) inverted. It has dimension
at most \(\dim R\).
Indeed a prime of larger height contracts to \(\m\) by the polynomial
height bound. It properly contains \(\m R[X]\), which has height
\(\dim R\). In a member nonzero on the closed fiber we can subtract
the higher terms with coefficients in \(\m\), then divide by the
leading unit to get a monic in the prime. Thus each localization
of \(R(X)\) at a prime satisfies the same hypotheses, and stable
freeness is preserved by base change.

By induction in the variables \(\mathbf T\), the module is free
over each local coefficient ring of \(R(X)\) after adjoining
\(\mathbf T\). Quillen patching \cite[Theorem~\(1'\)]{Quillen}
extends it over \(R(X)[\mathbf T]\) from its evaluation at
\(\mathbf T=0\), free by the one-variable result over \(R\)
and localization. The frame, its inverse and their identities
descend to inversion of a single monic in \(X\) by finite presentation.

This polynomial remains monic over every maximal localization of
\(R[\mathbf T]\). Horrocks' theorem \cite[Theorem~1]{Horrocks},
in the monic form \cite[Theorem~3]{Quillen}, gives freeness in
\(X\) over each such local base, regardless of its dimension.
Patching again, now in \(X\), extends the original
module from \(X=0\). This last evaluation is free by induction.

\medskip\noindent\emph{Extension and completion.}
For general \(D\), apply the local assertion at every maximal ideal
of \(D\). Quillen patching gives the asserted extension.
For local \(D\) the kernel of any unimodular row over \(B\) is
stably free and hence free. A linear completion can be made special
linear by rescaling a complementary row. In even length the given
row and a partner of pairing one split off a plane. The complement
is stably free, hence free. Repeating with a basis vector at each
step gives a symplectic basis, with zero complement in length two.
For \(I\subsetneq D\)
apply absolute completion over \(D\times_{D/I}D\) and use \(H^{-1}G\)
as in Section~\ref{prelim}. The unit ideal needs only absolute
completion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Put \(B=R[T_1,\ldots,T_n]\). Evaluation gives \(K_0(B)\simeq K_0(R)\)
by regular homotopy invariance
\cite[\S7, (1.1) and Proposition~4.1]{QuillenK}, and rank
identifies \(K_0(R)\) with \(\Z\) by locality. Thus every finite
projective has the class of a free module. Adding a common projective
gives an isomorphism, and adding a projective complement of the common
summand in a finite free module gives stable freeness. Since \(p\ge5\), \(6\) is a unit and Theorem~\ref{many}
applies.
\end{proof}

\begin{cor}\label{graded}
For \(D,B\) as in Theorem~\ref{many}, let \(r\in\Um_j(B)\),
\(j\ge2\). There is a \(G\in\SL_j(B)\) with
\(G(0)=I\) and \(r(0)G=r\). For even \(j\) we can take
\(G\in\Sp_j(B)\). In either case, if \(r\equiv r(0)\) modulo
\(I_0B\) for an ideal \(I_0\subset D\), we may take
\(G\equiv I\) modulo this ideal.

In particular, over a nonnegatively graded such \(D\), every
unimodular row of length \(j\ge2\) is equivalent to its
degree-zero part by a determinant-one matrix equal to the identity
modulo \(D_+\), symplectic for even \(j\).
\end{cor}

\begin{proof}
Apply Theorem~\ref{many} at each maximal ideal of \(D\) to
\(r(Z\mathbf T)\) with one additional variable \(Z\). The frames
and their finitely many identities spread to a finite principal
cover of \(\Spec D\). The dilation argument of Lemma~\ref{transport}
applies over \(B\) to this path in \(Z\), using the determinant equation
in the linear case. It gives a transport from \(r(0)\) to \(r\).
Its value at \(\mathbf T=0\) fixes \(r(0)\), so left multiplication
by the inverse of this value normalizes it.

For the relative statement use the absolute one on
\((r,r(0))\) over \(D\times_{D/I_0}D\), again finite of the same
dimension. Indeed if \(rw\dual=1\) and \(z=w(0)\), then
\((z+(1-rz\dual)w,z)\) is a dual over this double because
\(rz\dual\equiv1\bmod I_0B\). The two transports \(G_1,G_2\)
agree modulo \(I_0B\), start at the identity, and \(G_2\) fixes
\(r(0)\). Thus \(G_2^{-1}G_1\) has the required properties.

For the graded assertion the rule \(a_i\mapsto a_i Z^i\) on
homogeneous elements defines a ring map. Taking \(I_0=D_+\)
and evaluating the transport at \(Z=1\) gives the claim. This
is the Swan--Weibel substitution of \cite[Definition~2.3]{SS},
used there for four-entry rows in dimension three with local
degree-zero ring (Theorem~1.8).
\end{proof}

\section{A determinant criterion in arbitrary dimension}\label{lattice}

The minors of a generating matrix span the determinant ideal.
Freeness asks whether a single pair of columns in the module
attains a generator. This rank-two test is independent of powers
of rows and works in arbitrary dimension. Let \(R\) be regular local
of mixed characteristic \((0,p)\), with \(A=R[\mathbf T]\) for
any finite tuple of variables. Here \(D\) denotes a submodule.

\begin{prop}\label{detcrit}
For \(b\ge1\) set \(B_b=A/p^b A\). Let \(D\subset B_b^2\) be a
submodule such that
\[
 \pd_A(B_b^2/D)\le1.
\]
Let \(M\subset A^2\) be its inverse image. There is a nonzero
\(d\in R\), unique up to units, with
\[
 (d)=\im(\textstyle\bigwedge^2 M\longrightarrow
                \bigwedge^2 A^2=A).
\]
All rank-two projectives over \(A\) are free if and only if for every
such \(b,D\) there are columns \(u,v\in A^2\) with
\begin{equation}\label{dettest}
 \bar u,\bar v\in D,\qquad u_1v_2-u_2v_1=d .
\end{equation}
\end{prop}

\begin{proof}
In \(0\to M\to A^2\to B_b^2/D\to0\), dimension shifting
identifies the projective dimension condition with projectivity of
\(M\), also for zero quotient. This finite module becomes a free
plane on inverting \(p\). Since a regular local ring and its polynomial
ring are factorial, \(\bigwedge^2 M\) is a free line. Its map to
\(A\) is generically injective and the source is torsion-free.
The image contains \(p^{2b}\), so a generator divides this nonzero
constant. Degree over a domain forces it to lie in \(R\), and
\(A^\times=R^\times\).

The columns in \eqref{dettest} define a map \(A^2\to M\) whose
determinant is an isomorphism. Localizing shows it is an isomorphism.
Conversely any basis of \(M\) gives the equation after unit rescaling.
Generation alone follows from decomposable wedges spanning
\(\bigwedge^2M\).

Finally let \(P\) be a finite projective of rank two over \(A\). At each
local ring of \(R[1/p]\) the equal-characteristic theorem applies,
so patching gives extension after inverting \(p\). The evaluation at
\(\mathbf T=0\) is free over \(R\), hence \(P[1/p]\) is free.
For an isomorphism \(f:P[1/p]\to A[1/p]^2\), choose
\(a,d'\ge0\) clearing the denominators of \(f,f^{-1}\), respectively.
The two resulting maps compose in either order to multiplication
by \(p^{a+d'}\) by torsion-freeness. Thus \(p^af\) embeds \(P\)
as a lattice \(p^bA^2\subset M\subset A^2\) with
\(b=\max(1,a+d')\). Its reduction gives the required data.
\end{proof}

Equivalently one can seek matrices \(U,V'\) over \(A\) with
\(UV'=V'U=p^b I\) and \(\im(\bar U)=D\). Indeed a frame \(U\)
of \(M\) gives \(V'\) by expressing \(p^b I\) in that frame.
Conversely these identities make \(U\) injective and put \(p^b A^2\)
in its image, so the image condition gives \(\im U=M\).

\begin{prop}\label{square}
If \(A^2/M\) admits a finite filtration with successive quotients
\(A/(s_i^2)\), \(0\ne s_i\in A\), then \(M\) is free. For the
lattices above this constructs columns satisfying \eqref{dettest}.
\end{prop}

\begin{proof}
Pull the filtration back to \(A^2\) in descending order. A step
with \(s\) a unit has zero quotient. Otherwise the surjection
onto \(A/(s^2)\) in the current free frame is a row \(r=(a,b')\)
modulo \(s^2\). Thus \((a,b',s)=A\). Choose \(x,y,z\) with
\(ax+b'y+sz=1\) and set
\begin{equation}\label{squareform}
 n=\binom{-b'+sx}{a+sy},\qquad \ell=(n_2,-n_1),\qquad
 U=sI-n\ell,\qquad V'=sI+n\ell.
\end{equation}
Since \(\ell=r+s(y,-x)\), we have \(\ell n=0\),
\(UV'=V'U=s^2I\), \(\det U=s^2\), and
\[
 rn=s(1-sz),\qquad rU=s^2(zr-(1-sz)(y,-x)).
\]
The columns of \(U\) are in the kernel. At primes over \(s\) one
entry of \(r\) is a unit, so the kernel is locally free with
determinant ideal \((s^2)\). In a basis of the kernel the change of
basis has unit determinant by cancellation of \(s^2\ne0\). Away
from \(s\) the matrix is invertible. Thus its columns form a basis
of the kernel everywhere. Multiplying the successive matrices gives
a frame of \(M\). One unit rescaling realizes the prescribed \(d\).
\end{proof}

For example, with \(A=R[T]\) the matrix
\[
 \begin{pmatrix}p^2&0\\T&p^2\end{pmatrix}
 =\begin{pmatrix}p^2&0\\0&1\end{pmatrix}
  \begin{pmatrix}1&0\\T&p^2\end{pmatrix}
\]
has two successive cyclic quotients \(A/(p^2)\), since each factor
has a unit pivot and the left factor is injective. The cokernel
modulo \(p\) is \((A/p)\oplus(A/p)/(T)\), which is not projective
over \(A/p\).
Indeed \(T\) acts injectively on projectives over this polynomial
ring. Thus the filtration criterion does not require projectivity
of the first layer.

\section{Exact tests and relative comparisons at two and three}\label{small}

Three issues remain when \(6\) is not a unit. Rank two requires
cancelling a plane, length five requires linear completion, and
at two even the square root used to obtain the initial isometry
may be unavailable. Return to \(A=R[T]\) with \(R\) regular local
of dimension four and mixed characteristic \((0,p)\). Define
\[
 \mathcal C=\{c\in\m:\ c\text{ regular in }R,\ 
                         p\text{ regular on }R/c\}.
\]
For \(c\in\mathcal C\), allow \(b\in\m\) regular modulo \(c\)
such that \(p\) is regular modulo \((c,b)\). Denote the surface
\(R/(c,b)\) by \(S_{c,b}\). The sequences \(c,p\) and \(c,b,p\)
are regular in the indicated order. Thus \(R/c\) and \(S_{c,b}\)
are Cohen--Macaulay of dimensions three and two. Lifts are arbitrary
coefficientwise lifts unless a congruence is specified.

\clearpage
\begin{theorem}\label{criteria}
Every finite projective \(A\)-module is free if and only if the
following conditions hold.
\begin{enumerate}
\item For each \(c\in\mathcal C\) and \(v\in\Um_3((R/c)[T])\),
put \(u=(\lift v,c)\). There exists a row \(r\in A^4\) with
\begin{equation}\label{orth}
 uJ_4r\dual=0,\qquad
 (u_i r_j-u_j r_i\mid 1\le i<j\le4)=A .
\end{equation}
\item For all \(c,b\) as above and \(w\in\Um_3(S_{c,b}[T])\), the
row \((\lift w,b,c)\) completes in \(\SL_5(A)\).
\item If \(p=2\), every Pfaffian-one pencil \eqref{nil} over \(R\)
is stably elementarily congruent to the standard form.
\end{enumerate}
For odd \(p\), condition (1) alone is equivalent to freeness of all
rank-two projectives over \(A\). For \(p=2\) it is necessary in rank
two, and Proposition~\ref{detcrit} is an exact rank-two test.
\end{theorem}

\begin{proof}
The minors in \eqref{orth} make \(u,r\) a basis of a split
rank-two summand, as one sees by inverting each minor. This summand
is isotropic. Perfection followed by restriction onto its dual
gives partners \(v_1,v_2\) with the identity matrix of pairings
against \(u,r\). Replacing \(v_2\) by
\(v_2+\langle v_1,v_2\rangle u\) kills the cross pairing.
In paired order the Gram matrix is \(J_4\), so the four rows form
a symplectic matrix. Conversely its third row gives \(r\).
This equivalence holds for the individual row over any base.

Lemma~\ref{cut} with \(m=2\) and transport identify (1) with
symplectic completion of every unimodular four-entry row. For (2)
we use only the cuts in the proof of Proposition~\ref{five}, first
with \(m=3\) and then with \(m=2\). Prescribing \(p\) at each cut
keeps it regular on both Cohen--Macaulay quotients. Lifting the
changes as there identifies (2) with linear completion in length
five, without assuming that \(6\) is a unit.

Every finite projective here is stably free by regular \(K_0\) invariance.
For \(p=2\), condition (3) gives the stable isometry used in
Section~\ref{cancel}, since every normalized form reduces to a
pencil by Lemma~\ref{pencil}. For odd \(p\) the square root gives
the isometry directly. With (1) and (2) the one-variable
cancellations there prove sufficiency. In rank two at odd primes
only (1) is used in that cancellation.

For necessity in rank two, the quotient \(u^\perp/Au\) is then free
of rank two. A basis may be normalized to have pairing one, giving
(1). If all ranks are free, kernels of unimodular rows give (2).
Every perfect alternating form on a finite free module splits standard planes
successively, since the complements are projective and therefore
free. For Pfaffian one the isometry has determinant one. Evaluation
identifies \(K_1(R[T])\) with \(K_1(R)\) by regular homotopy
invariance, and \(\SK_1(R)=0\) by locality
\cite[III.1.4 and V.6.13.2]{WeibelBook}. Hence the isometry is
stably elementary, giving (3).
\end{proof}

Theorem~\ref{criteria} concerns one variable over a fixed ring.
For a fixed residue prime, its tests imposed on all four-dimensional
regular local bases of mixed characteristic are equivalent to
freeness in all finite polynomial tuples throughout dimensions at
most four. For a lower-dimensional base adjoin enough variables
to reach dimension four and localize at the maximal ideal generated
by them and \(\m\). Every inverted denominator evaluates to a unit,
so evaluation at zero retracts the extension and carries a basis
back to the original ring. The monic induction of
Section~\ref{cancel} now applies
for finite projectives. Each local ring of \(R(X)\) is regular
of dimension at most four. Where \(p\) remains a nonunit the
mixed-characteristic induction applies. Where \(p\) is invertible
the local ring contains \(\Q\), so use the equal-characteristic
theorem of Section~\ref{intro}.

\subsection*{The Hermite criterion over a singular base}
Let \(D\) be any Noetherian local ring of dimension at most four
and \(B=D[T]\), with no prime restriction. The same cancellation
argument gives an exact test for \(B\) to be Hermite. One needs
symplectic completion in length four, linear completion in length
five and surjectivity of
\[
                 H:\SK_1(B)\longrightarrow\WE(B).
\]
Indeed the last condition says precisely that every Pfaffian-one
form is isometric to a standard form after stabilization. An isometry
between such forms has determinant one, and equality in \(\WE\)
permits further stabilization and elementary congruence. This is
all that rank two needs before cancelling planes. Conversely, over a
Hermite ring the kernels and perpendicular complements used at the
end of the proof of Theorem~\ref{many} are stably free, hence free, giving both
completions and a symplectic basis for every such form.
When \(2\) is a unit, \(H\) is onto by the square-root argument.
For a regular local base \(\SK_1(B)=0\), which explains the stronger
appearance of condition (3) at \(2\).

\subsection{Surface classes represented by powers}
Fix an admissible pair \(c,b\) and put \(W=\WE(S_{c,b}[T])\).
One triple per symbol suffices in (2) by Proposition~\ref{triples}.
The elementary word lifts, and multiples of \(b,c\) correct the
lifts. By Proposition~\ref{images} the exact set of symbols
admitting a twenty-fourth power representative is
\[
 \mathcal P(W)=12HF(W)=
 \begin{cases}
 3W&\text{at }3,\\
 4HF(W)&\text{at }2.
 \end{cases}
\]
Such a symbol passes (2) by applying the factorial theorem to
the unpowered row with both constants appended. On the double
\(D_c\simeq R[Z]/(Z(Z-c))\) the argument also applies. Since \(c\)
is regular this is a hypersurface finite free over \(R\), so \(p\)
remains regular. The two regular cuts must be made on the double
itself and may yield a different surface.
There is no claim that ordinary completability factors through
\(W/\mathcal P(W)\), or that a class outside the image fails.

An elementary example illustrates the distinction. In split order put
\[
 C=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 N=\diag(C,C\dual),\qquad
 K=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix}.
\]
Then \(N^2=0\), \(KN\) is alternating, and
\(K(I+TN)=G\dual KG\) for the elementary \(G=\diag(I_2+TC,I_2)\).
Here \(\Pf K=-1\) in split order. Returning both forms to paired
order gives Pfaffian one and the elementary congruence is preserved.
Yet a constant-one twenty-fourth root of \(I+TN\) would require
\(24Q_1=N\) in degree one. A unit entry of \(N\) rules this out
at either small prime.

\subsection{The relative comparison on a three-dimensional divisor}

For a single zero-symbol triple the issue in the proof of
Theorem~\ref{append} is the last linear lift.
Given \(z\in\Um_3((R/c)[T])\) with \(V(z)=0\), choose
\(G\in\SL_4((R/c)[T])\cap E((R/c)[T])\) such that
\(M(z)=G\dual J_4G\) by Proposition~\ref{triples}. Put at least
one extra coordinate first, stabilize until elementary and lift
the word. The proof of Proposition~\ref{lift}(2) removes coordinates
down to size five unconditionally. Denote the first row of this
chosen lift in size five by \(q\equiv e\bmod c\).

The \emph{alignment} succeeds if \((q,e)\) over \(D_c[T]\)
completes in \(\SL_5\). The relative correction then lifts \(G\)
in size four. The lifted alternating form has first row a zero
followed by a unimodular lift of \(z\), so \((\lift z,c)\) is
elementary. A redundant slot in either cut on the double or a final
surface symbol in \(\mathcal P(W)\) suffices. One successful congruence suffices. For fixed \(G\), two size-five
lifts \(M,N\) differ on the right by \(M^{-1}N\equiv I\bmod c\),
so their paired rows are simultaneously completable. Failure to
certify a surface symbol by the power test leaves alignment undecided.

Now fix \(p=2\) or \(3\), \(c\in\mathcal C\), \(S=R/c\), and set
\[
 W=\WE(S[T]),\qquad
 K_N=\ker(W\longrightarrow\WE((S/p^N)[T])).
\]
In fact \(K_N=K_1\) for \(N\ge1\), where the subscripts refer to
reduction kernels. The kernel of \((S/p^N)[T]\to(S/p)[T]\) is
nilpotent, even though \((p)\subset S[T]\) need not be.
Reduction of \(\WE\) across any nilpotent ideal is injective.
Indeed, if a form becomes stably standard by elementary congruence
downstairs, stabilize and lift the word. The resulting form reduces
to \(J\). Its first pair has unit pairing, so elementary operations
with coefficients in the ideal clear the cross terms. The complement
still reduces to the standard form. Iteration gives blocks
\(a_iJ_2\) with \(\prod a_i=1\). Scaling one coordinate of each
block by \(a_i^{-1}\) is a determinant-one diagonal operation and
hence elementary. This proves the asserted equality of kernels.

Write \(K=K_1\) for this common kernel. Its twelfth-power image
is \(6HF(K)\). At \(3\) it is \(3K\), since \(HF=2\) and
division by four on the two Witt groups commutes with reduction.
At \(2\) the image is \(2HF(K)\). Indeed, for \(w=[JD]\in K\)
the cubic root above gives \(w'=[JQ]\) with \(3F(w')=F(w)\).
Reducing gives \(3F(\bar w')=0\). Multiplication by three is
injective on \(\NK_1(S/p)\) by the companion matrix argument,
so \(F(\bar w')=0\). Now \(Q\dual(JQ)Q=JD\) gives
\(w=w'+HF(w')\) by \eqref{congr}. Hence \(\bar w'=0\), without
any injectivity assumption on \(F\).

In the next proposition normalization means replacing \(w\) by an
elementary translate congruent to \(e\) modulo \(p^{N_p}\), with
\(N_p\) fixed by Lemma~\ref{rational}. For the resulting \(s\),
the product triple is formed by giving \(v,s^-\) common tails as
in Lemma~\ref{pairing} and multiplying the complementary heads,
as in \eqref{twosums}. Success refers to one alignment of this
particular product as just defined.
\begin{prop}\label{relative}
Suppose \(v\in\Um_3(S[T])\) satisfies
\begin{equation}\label{relativeimage}
 V(v)\in6HF(K).
\end{equation}
Choose a triple \(w\) with \(V(w)\in K\) and
\(V(v)=6HF(V(w))\). After the normalization of \(w\) below, set
\(s=P_{12}(w)\) and form the product triple in Lemma~\ref{pairing}
for \(v,s^-\). If the alignment for this zero-symbol product succeeds,
then \((\lift v,c)\) satisfies \eqref{orth}.
\end{prop}

\begin{proof}
Proposition~\ref{triples} represents a witness in \(K\) for
\eqref{relativeimage} by a triple \(w\). Take \(N=N_p\).
Since \(K=K_N\) and \(\dim S/p^N=\dim S/p=2\), the zero-symbol
reduction of \(w\) is elementary by Proposition~\ref{triples}.
Lifting the elementary word gives the stated normalization.
By \eqref{even} the powered symbol is unchanged, so \(V(s)=V(v)\).
Write \(w=e+p^N w_0\) and choose the lift
\(e+p^N\lift{w_0}\) over \(A\). After \eqref{adjust} with \(q=12\),
Lemma~\ref{rational} and transport give a symplectic completion
of the appended row for \(s\). This holds for every lift of \(s\)
since differences can be cleared using \(c\).

By \eqref{opposites} and \eqref{twosums}, the product triple has
symbol zero and appended class \(\alpha(v)-\alpha(s)\).
This uses the subgroup \(\Gamma_c\) without assuming it is a graph.
The alignment kills this difference. Transport gives a symplectic
completion of \((\lift v,c)\), hence \eqref{orth} by the first
paragraph of the proof of Theorem~\ref{criteria}.
\end{proof}

One can instead pair \(v\) and \(s\) separately with any triple of
symbol \(-V(v)\). Success of both alignments gives the same conclusion
by cancellation. Choosing \(s^-\) makes the second comparison
unnecessary. The test also covers a twenty-fourth power with root
symbol in \(K\). Squaring the head of the root sends its symbol
to \(HF\) of that symbol by \eqref{even}, still in \(K\) by
naturality.

At \(3\) one can also start with \(V(v)\in3W\). Choose \(w\)
with \(V(v)=V(P_{12}(w))\) by \eqref{imagesEq}. A successful
comparison gives elementary equivalence of the appended row to
\(P_{12}(\lift w,c)\). Lemma~\ref{prime} acts on this representative
by a symplectic change to make it \(e\) modulo \(3\). Unless it
is elementary, a fresh cut preserving regularity of \(3\) and the
relative middle entries gives a triple \(v'\) with symbol in the
new kernel \(K'\). Membership in \(3K'\) and the alignment on this
cut still have to be checked. A completion then returns to the
original row by undoing the symplectic change and using transport.

At either small prime functoriality gives only
\[
 6HF(K)\ \subseteq\ 6HF(W)\cap K.
\]
Functoriality alone cannot give equality. For instance, for
multiplication by \(12\) on the additive group \(M=\Z_{(p)}\), one has
\(12(pM)\subsetneq 12M\cap pM=12M\) at both primes.
This example concerns abelian groups and does not establish strict
inclusion for these Witt groups. For the symbols here, write
\(L=6HF\) and let \(\pi\) denote reduction modulo \(p\). If \(Lx\in K\), then
\[
 Lx\in L(K)\quad\Longleftrightarrow\quad
 \pi(x)\in\pi(\ker L).
\]
Indeed all preimages of \(Lx\) form the coset \(x+\ker L\).
Vanishing of the powered symbol after reduction therefore leaves a
lifting condition on its root. Proposition~\ref{relative} requires
such a root and a successful alignment. Failure of this sufficient test on
one cut does not imply that the appended row lacks a completion.

\subsection{A uniform power under an elementary period}

The twelfth power requires only elementary reduction modulo \(p\).
An elementary period over the original polynomial ring is an
additional hypothesis that reduces the exponent further.

\begin{cor}\label{smallpower}
Let \(R\) be Noetherian local of dimension at most four with
residue characteristic \(p=2\) or \(3\), and assume \(p\) is
regular in \(R\). Let \(u\in\Um_4(R[T])\) be elementary modulo
\(p\). Then \(P_{12}(u)\) completes symplectically. If moreover
\(P_{p^h}(u)\) is elementary for some \(h\ge1\), then \(P_4(u)\)
at \(2\), respectively \(P_3(u)\) at \(3\), completes
symplectically.
\end{cor}

\begin{proof}
Write \(u=(a,t)\), \(x=[a,t]\), \(x'=[-a,t]\) and \(y=[a^2,t]\)
in the elementary orbit group. If \(ab\equiv1\bmod(t)\), the
inverse and square multiplication formulas in Section~\ref{prelim}
give \(-x'=[b,t]\) and \([b,t]+y=[ba^2,t]=[a,t]\).
Thus \(y=x+x'\) and
\[
 [P_{2i}(u)]=iy\quad(i\ge1),\qquad
 [P_{2i+1}(u)]=x+iy\quad(i\ge0).
\]
A sign change normalizes the elementary group and sends \(e\)
to an elementary row, so \(x'\) depends only on \(x\). Thus positive
powers respect elementary equivalence. Lift a word making \(u\)
equal to \(e\) modulo \(p\). Its first entry is now a unit modulo
\(p^{N_p}\), so a second lifted word makes \(u\) equal to \(e\)
at this precision. For any \(b'\ge1\), \(P_{b'}\) of this
representative retains the congruence. Lemma~\ref{rational} and
transport therefore complete \(P_{12b'}(u)\).

Set \(m=p^h\). For \(m=2^h\) we have \((m/2)y=0\). Adding \(m\)
to a positive exponent preserves parity and changes the class by
this zero element. For \(m=3^h\), both \(x+((m-1)/2)y\) and
\(x'+((m-1)/2)y\) vanish by the period and its sign change.
Thus \(x=x'\), \(y=2x\) and \(mx=0\), so \([P_j(u)]=jx\).
In either case equal positive exponents modulo \(m\) give equal
classes. Put \(q=4\) at two and \(q=3\) at three.
Since \(12/q\) is prime to \(m\), choose \(b'\ge1\) with
\((12/q)b'\equiv1\bmod m\). Then \(P_q(u)\sim_E P_{12b'}(u)\),
and transport finishes the proof.
\end{proof}

These tests do not decide freeness in general in dimension
four at \(p=2,3\). For a four-entry row over a five-dimensional base,
the strict inequality \(2m>d-1\) in Lemma~\ref{cut} fails with
\(m=2\). After four specializations the two bad incidences can
still have dimension zero. The estimate no longer implies emptiness.

\subsection*{Scope of the computations}
The accompanying program checks selected identities for the plane
operations, transfers, opposite triples, powers and lattice frames.
It checks the square-root isometry on a pencil of nilpotence index three.
For a symbolic pair of two-by-two matrices it checks the prescribed
first row, reduction and alignment in relative completion.
It also tests interpolation and cyclic kernels in finite examples.
The dimension estimates, orbit comparisons, homotopy calculations
and freeness assertions are proved in the text. The program neither
constructs the universal field matrices nor verifies those theorems.

\subsection*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}